\documentclass[11pt]{amsart}

\usepackage{iftex}
\usepackage[T1]{fontenc}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{xurl}
\usepackage[colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=red]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{setup}[theorem]{Set-up}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{label=\textup{(\roman*)},itemsep=4pt}
\DeclareMathOperator{\lct}{lct}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Div}{div}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\simQ}{\sim_{\QQ}}

\title{K-stability of Fano weighted hypersurfaces of index 1}

\author{Xian Wu}

\email{scalarscales@gmail.com}

\date{\today}
\subjclass[2020]{14J45, 14E30, 32Q20, 14J70.}
\keywords{K-stability, stability threshold, Fano varieties, weighted hypersurfaces.}

\begin{document}

\begin{abstract}
We prove that every integral, well-formed, quasi-smooth weighted hypersurface $X_d \subset \PP(a_0, \dots, a_{n+1})$ of dimension $n \ge 2$ and index $1$ is uniformly K-stable, with $\delta(X; -K_X) \ge \frac{3}{2}$ for $n = 2$ (sharp) and $\delta(X; -K_X) \ge \frac{n(n+1)}{n^2+1}$ for $n \ge 3$ (and $\delta(X; -K_X) \ge \frac{n+1}{n}$ away from a low-dimensional singular locus). For $n \ge 4$, we also show that the minimum of $\delta(X; -K_X)$ over all such hypersurfaces $X_{2n+3} \subset \PP(1^{n-1}, 2, 2, n+1)$ equals $\frac{(n+1)(n+2)}{3n+2}$.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}
\label{sec:intro}

We work over the field of complex numbers $\CC$.

Let $X$ be a $\QQ$-Fano variety, that is, a normal projective variety with klt singularities such that $-K_X$ is an ample $\QQ$-Cartier divisor. Following Fujita--Odaka and Blum--Jonsson~\cite{BJ20}, the stability threshold (or $\delta$-invariant) of $X$ is
\[
  \delta(X; -K_X) := \inf_v \frac{A_X(v)}{S_{-K_X}(v)},
\]
where the infimum runs over all divisorial valuations $v$ over $X$. By~\cite[Theorem~B]{BJ20}, $X$ is uniformly K-stable if and only if $\delta(X; -K_X) > 1$.

A central class of singular Fano varieties is given by quasi-smooth weighted hypersurfaces
\[
  X = X_d = (F = 0) \subset \PP(a_0, \dots, a_{n+1}), \qquad d = \sum_{i=0}^{n+1} a_i - 1,
\]
of Fano index $1$. Sano and Tasin posed the following question.

\begin{question}[{\cite[Question~1.6]{ST24}}]
\label{ques:ST}
Is every quasi-smooth Fano weighted hypersurface of index $1$ K-stable?
\end{question}

In dimension $2$, the index-$1$ case follows from earlier work on singular del Pezzo surfaces including~\cite[Theorem~1.7 and Corollary~1.8]{CPS21}; for the classification varying the index in dimension $2$, see~\cite{JKW26}. In dimension $3$, the terminal index-$1$ case was established in~\cite[Theorem~1.5]{CO24}. In arbitrary dimension, Sano and Tasin proved K-stability under the hypothesis that some nonunit weight divides the degree $d$~\cite[Theorem~1.1]{ST24}. More recently, Campo, Fujita, Sano, and Tasin treated the case of at most two nonunit weights~\cite[Theorems~1.1 and~1.3]{CFST26}, and singled out the family $X_{2n+3} \subset \PP(1^{n-1}, 2, 2, n+1)$ on~\cite[pp.~1--3]{CFST26}, obtaining a bound for a general member in~\cite[Corollary~1.4]{CFST26}.

Question~\ref{ques:ST} does not explicitly record the dimension restriction $n \ge 2$ or well-formedness, both of which are necessary (Example~\ref{ex:boundary}). Our first main theorem answers the precise version of Question~\ref{ques:ST} affirmatively in all dimensions, with an explicit dimension-only lower bound that is sharp in dimension $2$ and has asymptotic gap $1 + \frac{1}{n} + O(n^{-2})$ in higher dimensions.

\begin{theorem}
\label{thm:main}
Let $n \ge 2$ and let $a_0 \le a_1 \le \dots \le a_{n+1} = b$ be positive integers. For every integral, well-formed, and quasi-smooth hypersurface
\[
  X = X_d = (F = 0) \subset \PP(a_0, \dots, a_{n+1}), \qquad d = \sum_{i=0}^{n+1} a_i - 1,
\]
the variety $X$ is klt and $\QQ$-Fano, with
\begin{equation}
\label{eq:thm-main}
  \delta(X; -K_X) \ge \begin{cases}
    \dfrac{3}{2} & \text{if } n = 2,\\[8pt]
    \dfrac{n(n+1)}{n^2 + 1} = 1 + \dfrac{n - 1}{n^2 + 1} & \text{if } n \ge 3.
  \end{cases}
\end{equation}
In particular, $X$ is uniformly K-stable. For $n = 2$, equality $\delta(X; -K_X) = 3/2$ is attained on smooth cubic surfaces with an Eckardt point and on $X_{15} \subset \PP(1, 3, 5, 7)$.
\end{theorem}

Theorem~\ref{thm:main} allows nonterminal singularities and requires neither unit weights nor divisibility of the degree by a nonunit weight (see Example~\ref{ex:threefold-41}). Every estimate in its proof gives a common positive gap before taking the infimum, so no result on the attainment of $\delta(X; -K_X)$ is used. Notice also that for $n \ge 3$, the bound $\frac{n(n+1)}{n^2+1}$ strictly improves the elementary threshold $\frac{2(n+1)}{2n+1}$ (doubling the asymptotic gap away from $1$) and is already sharp for our global combination of projection and weight-product bounds at $n = 3$ (Remark~\ref{rem:sharpness-n}).

Our second main theorem refines~\eqref{eq:thm-main} in dimensions $n \ge 3$, showing that the stronger threshold $\frac{n+1}{n}$ holds everywhere except possibly on a small singular locus in the single top-degree non-divisible regime $d = nb + e$.

\begin{theorem}
\label{thm:N-over-n}
Let $n \ge 3$ and let $X = X_d \subset \PP(a_0, \dots, a_{n+1})$ satisfy the hypotheses of Theorem~\ref{thm:main}.
\begin{enumerate}
  \item If $b = 1$, or $b \mid d$, or $d < nb$, then $\delta(X; -K_X) \ge \frac{n+1}{n}$.
  \item Suppose $b > 1$, $b \nmid d$, and $d = nb + e$ with $1 \le e < b$. Write $z_0, \dots, z_{n+1}$ for coordinates of weights $a_0 \le \dots \le a_{n+1} = b$, and let $P_b$ be the weight-$b$ coordinate point.
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
    \item If $e = 1$, then $z_0$ is the unique unit-weight coordinate, $H_0 := (z_0 = 0) \subset X$ is an irreducible normal prime divisor $\sim -K_X$ whose affine cone is smooth away from at most finitely many lines, and $\delta_p(X; -K_X) \ge \frac{n+1}{n}$ holds for every $p \in X$ outside the finite set of non-quasi-smooth points of $H_0$ distinct from~$P_b$.
    \item If $e \ge 2$, then $\delta_p(X; -K_X) \ge \frac{n+1}{n}$ holds for every $p \in X$ outside the locus
    \[
      \Sigma_{01} := \Bigl\{p \in X \setminus \{P_b\} \;\Big|\; z_0(p) = z_1(p) = 0 \text{ and } \frac{\partial F}{\partial z_k}(p) = 0 \text{ for all } k \ge 2\Bigr\},
    \]
    which has dimension at most~$1$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

Our third main theorem determines the sharp minimum of $\delta(X; -K_X)$ over all members of the family highlighted in~\cite{CFST26}.

\begin{theorem}
\label{thm:family}
For each $n \ge 4$, taking the minimum over all integral, well-formed, and quasi-smooth hypersurfaces $X_{2n+3} \subset \PP(1^{n-1}, 2, 2, n+1)$ gives
\begin{equation}
\label{eq:thm-family}
  \min_{X_{2n+3} \subset \PP(1^{n-1}, 2, 2, n+1)} \delta(X; -K_X) = \frac{(n+1)(n+2)}{3n+2}.
\end{equation}
\end{theorem}

For example, the minimum is $15/7$ in dimension $4$. In Section~\ref{sec:thm-B}, we exhibit an explicit equation~\eqref{eq:sharp-eq} realizing~\eqref{eq:thm-family} together with a prime divisor computing it; there is no claim of constancy over the family.

\medskip
\noindent\textbf{Acknowledgements.}
The main body of this paper was developed with ChatGPT~6.3~Astra, and Gemini~Neon assisted with subsequent revision and writing refinement. The author assumes full responsibility for verifying the correctness of all mathematical arguments, calculations, citations, and the final manuscript.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Weighted hypersurfaces and boundary examples}

Let $n \ge 2$ and let $a_0 \le a_1 \le \dots \le a_{n+1} = b$ be positive integers. Consider a hypersurface
\[
  X = X_d = (F = 0) \subset \PP := \PP(a_0, \dots, a_{n+1}), \qquad d = \sum_{i=0}^{n+1} a_i - 1.
\]

\begin{definition}
\label{def:well-formed-qs}
The weighted projective space $\PP(a_0, \dots, a_{n+1})$ is \emph{well-formed} if deleting any single weight leaves a tuple with greatest common divisor~$1$. A hypersurface $X \subset \PP$ is \emph{well-formed} if $\PP$ is well-formed and $\codim_X(X \cap \Sing \PP) \ge 2$. It is \emph{quasi-smooth} if its affine cone $(F = 0) \subset \AAf^{n+2}$ is smooth away from the origin.
\end{definition}

When $X$ is integral, well-formed, and quasi-smooth of dimension $n \ge 2$, the weighted Euler vector field is transverse to each slice obtained by setting a nonzero coordinate equal to~$1$. These slices are smooth, and their finite cyclic quotient maps onto the open charts of $X$ are unramified in codimension one because $\PP$ and $X$ are well-formed. Hence $X$ is normal and $\QQ$-factorial with klt quotient singularities. Write $H := \OO_X(1)$ for the corresponding Weil divisor class; a sufficiently divisible positive multiple of $H$ is very ample. Adjunction on the smooth ambient locus and reflexive extension give the first formula below, while the other two follow from the Hilbert series and depth at the vertex of the hypersurface ring (see~\cite[\S2]{ST24}):
\begin{equation}
\label{eq:basic-geometry}
  -K_X \simQ H, \qquad H^n = \frac{d}{\prod_{i=0}^{n+1} a_i}, \qquad H^0\bigl(X, \OO_X(m)\bigr) = R_m,
\end{equation}
where $R := \CC[z_0, \dots, z_{n+1}]/(F)$. Thus $H$ is ample and $\QQ$-Cartier; we do not assume that $H$ is Cartier. Set $N := n + 1$. Note that for any $i \neq j$, since $n \ge 2$ leaves at least two remaining positive weights,
\begin{equation}
\label{eq:d-gt-sum}
  d > a_i + a_j.
\end{equation}

\begin{example}
\label{ex:boundary}
Both $n \ge 2$ and ambient well-formedness are essential in Theorem~\ref{thm:main}.
\begin{enumerate}
  \item If $n = 1$, a smooth plane conic $X_2 \subset \PP(1, 1, 1)$ is $\PP^1$, with $A = S_{-K} = 1$ at any point; its nontrivial one-parameter automorphisms preclude K-stability.
  \item Without ambient well-formedness, the quasi-smooth hypersurface $s^2 y + y^4 + u^4 + v^4 = 0$ in $\PP(3, 2, 2, 2)$ has formal index~$1$ (its gradient vanishes only at the origin). Passing to the second Veronese and setting $w = s^2 + y^3$ gives the same coarse space as the well-formed index-$2$ hypersurface $w y + u^4 + v^4 = 0$ in $\PP(3, 1, 1, 1)$. A one-parameter group acts with opposite weights on $w$ and $y$, so the two opposite product test configurations rule out K-stability.
\end{enumerate}
\end{example}

\subsection{Valuations, complete series, and finite comparison}

On a normal projective variety $Z$ with a big and nef $\QQ$-Cartier class $L$, let $v = \ord_T$ for a prime divisor $T$ on a smooth birational model $f \colon Y \to Z$. For sufficiently divisible $m$ (so that $mL$ is Cartier), write $h_m := h^0(Z, mL)$ and set
\[
  S_L(v) := \frac{\int_0^\infty \vol(f^* L - tT)\, dt}{\vol(L)}, \qquad
  S_m(L; v) := \max_{\mathcal{B}} \frac{\sum_{s \in \mathcal{B}} v(\Div s)}{m h_m},
\]
where the maximum is taken over all bases $\mathcal{B}$ of $H^0(Z, mL)$. Any two finite filtrations admit a common adapted basis by lifting bases of successive double subquotients~\cite[Lemma~3.1]{AZ22}. We use~\cite[Corollaries~2.10 and~3.6]{BJ20} in the form
\begin{equation}
\label{eq:bj-convergence}
  S_m(L; v) \longrightarrow S_L(v), \qquad
  S_m(L; v) \le (1 + \varepsilon) S_L(v) \quad (m \gg_\varepsilon 1),
\end{equation}
where the second inequality holds simultaneously for all divisorial valuations $v$. Both statements apply to any big line bundle (as the proof of~\cite[Corollary~3.6]{BJ20} depends only on equidistribution in the Okounkov body and concavity of the Boucksom--Chen transform); for $\QQ$-Cartier classes, take a Cartier multiple and scale back to the original degree.

Write $\delta_p(Z, \Delta; L)$ for the infimum of $A_{Z, \Delta}(v) / S_L(v)$ over all divisorial valuations $v$ over $Z$ whose center $c_Z(v)$ contains $p$. We require the pair $(Z, \Delta)$ to be $\QQ$-Gorenstein only near the generic point of the center (hence in any open neighborhood of $p$) and always use global section spaces. When $\Delta = 0$ we write $\delta_p(Z; L)$, and $\delta(Z; L)$ denotes the global infimum over all prime divisors over~$Z$.

\begin{proposition}[Finite comparison; cf.~{\cite[Chapter~5]{KM98}, \cite[Proposition~4.4]{ST24}}]
\label{prop:finite-comp}
Let $\sigma \colon Z' \to Z$ be a finite surjection of normal projective varieties, $q \in Z'$ a point with $\sigma(q) = p$, and suppose $K_{Z'} + \Delta' = \sigma^*(K_Z + \Delta)$ in a neighborhood of $q$. Then for every big and nef $\QQ$-Cartier class $L$ on~$Z$,
\begin{equation}
\label{eq:finite-comp}
  \delta_p(Z, \Delta; L) \ge \delta_q(Z', \Delta'; \sigma^* L).
\end{equation}
\end{proposition}

\begin{proof}
Let $v = \ord_T$ be a divisorial valuation over $Z$ with $p \in c_Z(v)$. Let $Z'' \to Z$ be the normalization of $Z$ in a Galois closure of $\CC(Z')/\CC(Z)$. For any divisorial extension $w$ of $v$ to $\CC(Z'')$, finiteness of $Z'' \to Z$ implies that $c_{Z''}(w)$ maps onto $c_Z(v)$, hence meets the fiber over $p$. By transitivity of the Galois group on the fiber over $p$, we may move $w$ so that $c_{Z''}(w)$ contains a chosen lift of $q$. Restricting to $\CC(Z')$ and normalizing to a primitive valuation gives a divisorial valuation $v' = \ord_{T'}$ with $q \in c_{Z'}(v')$ and $v'|_{\CC(Z)} = r v$ for a positive integer~$r$.

Since $q \in c_{Z'}(v')$, the generic point of $c_{Z'}(v')$ lies in every open neighborhood of $q$, so the ramification formula~\cite[Proposition~5.20]{KM98} yields $A_{Z', \Delta'}(v') = r A_{Z, \Delta}(v)$. Normalize a smooth model $f \colon Y \to Z$ carrying $T$ in $\CC(Z')$ and resolve to obtain $\tau \colon Y' \to Y$ and $f' \colon Y' \to Z'$ carrying $T'$. Because $v'|_{\CC(Z)} = rv$, the pullback $\tau^* T$ contains $T'$ with coefficient at least $r$, so
\[
  \vol(f'^* \sigma^* L - rt T') \ge \vol\bigl(\tau^*(f^* L - tT)\bigr) = (\deg \sigma) \vol(f^* L - tT).
\]
Integrating in $t' = rt$ and dividing by $\vol(\sigma^* L) = (\deg \sigma) \vol(L)$ yields $S_{\sigma^* L}(v') \ge r S_L(v)$. Hence $A_{Z, \Delta}(v)/S_L(v) \ge A_{Z', \Delta'}(v')/S_{\sigma^* L}(v') \ge \delta_q(Z', \Delta'; \sigma^* L)$, proving~\eqref{eq:finite-comp}.
\end{proof}

\section{Cuts, barycenters, and surfaces}
\label{sec:cuts-surfaces}

\subsection{Inductive cuts}

\begin{lemma}[A cut]
\label{lem:cut}
Let $Z$ be a normal projective variety of dimension $r \ge 2$, and let $P \simQ L$ be a prime divisor through $p \in Z$. Suppose that either
\begin{enumerate}
  \item $Z$ and $P$ are smooth at $p$, and either $L$ is ample $\QQ$-Cartier, or $L$ is big and semiample Cartier and $P \sim L$; or
  \item $L$ is ample $\QQ$-Cartier, $P$ is normal, and near $p$ the pair $(Z, P)$ is a finite quotient of a smooth variety and a smooth divisor unramified in codimension one on~$Z$.
\end{enumerate}
On the normalization $\nu \colon P^\nu \to P$, let $L_P := \nu^*(L|_P)$ and let $\Delta_P := \Diff_{P^\nu}(0)$ \textup{(}so $\Delta_P = 0$ in case~\textup{(i)}, and $P^\nu = P$ in case~\textup{(ii)}\textup{)}. Then $L_P$ is big and nef and
\begin{equation}
\label{eq:cut-bound}
  \delta_p(Z; L) \ge \min\left\{ r + 1,\; \frac{r+1}{r}\, \delta_p(P^\nu, \Delta_P; L_P) \right\}.
\end{equation}
\end{lemma}

\begin{proof}
In the ample cases $L_P$ is ample; in the semiample Cartier case $L_P$ is semiample Cartier with $L_P^{r-1} = L^{r-1} \cdot P = L^r > 0$, hence big and nef. Fix a divisorial valuation $v$ over $Z$ with $p \in c_Z(v)$. Choose a positive integer $M$ such that $MP$ and $ML$ are Cartier with $MP \sim ML$ (taking $M = 1$ in the semiample Cartier case), and let $m$ range over large multiples of~$M$.

Following~\cite[\S3]{AZ22}, adapt a basis of $H^0(Z, mL)$ to $v$ and $\ord_P$, and write its normalized basis divisor as $c_m P + \Gamma_m$ with $P \not\subset \Supp(\Gamma_m)$. Since $P \simQ L$ and $L$ is big and nef, intersecting with $L^{r-1}$ shows that the $j$-th graded piece $W_j$ of the $\ord_P$-filtration can be nonzero only for $0 \le j \le m$, and $c_m = S_m(L; \ord_P) \to \int_0^1 (1 - t)^r\, dt = 1/(r + 1)$ by~\eqref{eq:bj-convergence}.

Write $j = Mk + i$ with $0 \le i < M$. Fix a large multiple $c$ of $M$ so that for each $0 \le i < M$ there is a global section $\tau_i \in H^0(Z, \OO_Z(cL + iP))$ generating $\OO_Z(cL + iP)$ at the generic point of $P$: in the ample cases use global generation of finitely many coherent twists by $cL$, and in the semiample Cartier case $M = 1, i = 0$ and $cL$ is base-point-free. In a local trivialization of $cL$ at the generic point of $P$, $\tau_i$ has order $-i$ in $\OO_{Z, P}$ (its effective Weil divisor $D_{\tau_i} \sim cL + iP$ does not contain~$P$). Dividing by $k$ copies of the canonical section of $MP \sim ML$, multiplying by $\tau_i$, and restricting to $P^\nu$ yields injections
\[
  W_j \hookrightarrow H^0(P^\nu, m_j L_P), \qquad m_j := m - Mk + c = m - j + O(1).
\]
Notice every $m_j$ is divisible by $M$ and satisfies $m_j \ge c$. In both cases~(i) and~(ii), $Z$ is $\QQ$-factorial near $p$ and $\nu$ is an isomorphism near $p$, so both $\Div(s) - jP$ and $D_{\tau_i}$ are effective $\QQ$-Cartier divisors near $p$ not containing $P$; thus adding $D_{\tau_i}|_P$ can only increase vanishing orders.

Fix $\varepsilon > 0$ and take $c$ large enough that~\eqref{eq:bj-convergence} holds for $L_P$ on $P^\nu$ at every multiple $m_j \ge c$ of~$M$. Completing the restricted bases to full bases of $H^0(P^\nu, m_j L_P)$, every divisorial valuation $w$ over $P^\nu$ centered through $p$ satisfies
\[
  w\bigl(\Gamma_m|_{P^\nu}\bigr) \le (1 + \varepsilon) S_{L_P}(w)\, \frac{\sum_{j=0}^m m_j h^0(P^\nu, m_j L_P)}{m h_m}.
\]
Because $L_P^{r-1} = L^r$, the fraction tends to $r \int_0^1 (1 - t)^r\, dt = r/(r + 1)$ as $m \to \infty$ (with $c$ fixed). Fix $\lambda > 0$ strictly below the right-hand side of~\eqref{eq:cut-bound}. Taking $\varepsilon$ small and then $m$ large ensures $\lambda c_m < 1$ and $w(\lambda \Gamma_m|_{P^\nu}) \le \eta A_{P^\nu, \Delta_P}(w)$ for a uniform constant $\eta < 1$ and all $w$ centered through $p$. Hence $(P^\nu, \Delta_P + \lambda \Gamma_m|_{P^\nu})$ is klt near $p$. In case~(i) $\Delta_P = 0$, while in case~(ii) pulling back to the local smooth cover shows $\Diff_P(\lambda \Gamma_m) = \Delta_P + \lambda \Gamma_m|_P$. By Kawakita's inversion of adjunction~\cite{Kaw07}, $(Z, P + \lambda \Gamma_m)$ is lc near $p$. As $\lambda c_m < 1$, we get $A_Z(v) \ge v(P) + \lambda v(\Gamma_m) \ge \lambda S_m(L; v)$. Letting $m \to \infty$ and $\lambda$ approach the bound proves~\eqref{eq:cut-bound}.
\end{proof}

\subsection{First exponents at smooth points and barycenter bounds}

At a smooth point $q$ of an $r$-dimensional projective variety $Z$, choose regular parameters $z_1, \dots, z_r \in \OO_{Z, q}$ and compare Taylor exponents in $\ZZ_{\ge 0}^r$ lexicographically. Taking closures of the local flag $(z_1 = \dots = z_k = 0)$ gives a local flag with Okounkov body $K \subset \RR_{\ge 0}^r$ and barycenter $\beta = (\beta_1, \dots, \beta_r)$ for any big $\QQ$-Cartier class~$L$.

\begin{lemma}
\label{lem:first-exp-barycentre}
With the notation above:
\begin{enumerate}
  \item If a nonzero $f \in \OO_{Z, q}$ has lexicographic first exponent $\alpha = (\alpha_1, \dots, \alpha_r)$, then
  \begin{equation}
  \label{eq:lct-first-exp}
    \lct_q(f) \ge \frac{1}{\max_{1 \le i \le r} \alpha_i},
  \end{equation}
  with $1/0 = +\infty$.
  \item For $L$ big,
  \begin{equation}
  \label{eq:delta-barycentre}
    \delta_q(Z; L) \ge \frac{1}{\max_{1 \le i \le r} \beta_i}.
  \end{equation}
  \item Suppose $0 \in K$, and put $V := \vol_{\RR^r}(K)$ and $T := \max_{t \in K} t_i$. If the face $K \cap \{t_i = 0\}$ has $(r-1)$-dimensional volume at least $A > 0$, then the first inequality below holds; the second holds without any face hypothesis:
  \begin{equation}
  \label{eq:barycentre-bounds}
    \beta_i \le \frac{r V}{(r+1) A}, \qquad \beta_i \le \frac{r T}{r+1}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Induct on $r$. For $r = 1$, this is immediate. For $r \ge 2$, write $f = z_1^{\alpha_1} g$; then $g|_{z_1 = 0}$ is nonzero with first exponent $(\alpha_2, \dots, \alpha_r)$. Put $c := 1 / \max_i \alpha_i$. By induction $((z_1 = 0), c \Div(g|_{z_1 = 0}))$ is lc at $q$. Inversion of adjunction~\cite{Kaw07} gives $(Z, (z_1 = 0) + c \Div(g))$ lc near $q$, and lowering the coefficient of $(z_1 = 0)$ to $c \alpha_1 \le 1$ proves~\eqref{eq:lct-first-exp}.

(ii) The first-exponent filtration on $H^0(Z, mL)$ has one-dimensional graded pieces. By~\cite[Theorem~A]{LM09}, $K$ has volume $V = \vol(L)/r!$, and the $h_m$ distinct exponents divided by $m$ equidistribute in $K$. For a fixed divisorial valuation $v$ with $q \in c_Z(v)$, adapt a basis of $H^0(Z, mL)$ to both $v$ and the first-exponent filtration, apply~\eqref{eq:lct-first-exp} to the product of the basis elements, and pass to the limit $m \to \infty$ using~\eqref{eq:bj-convergence}.

(iii) The case $r = 1$ is immediate. For $r \ge 2$, let $g(t) := \vol_{r-1}(K \cap \{t_i = t\})$ on $[0, T]$, extended by $0$ for $t > T$. Coning the face $K \cap \{t_i = 0\}$ to a point achieving $t_i = T$ gives $T \le T_0 := rV/A$. Compare $g(t)$ with $h(t) := A(1 - t/T_0)^{r-1}$ on $[0, T_0]$ (which has the same integral~$V$). By Brunn--Minkowski, $g(t)^{1/(r-1)} - h(t)^{1/(r-1)}$ is concave on $[0, T]$ and nonnegative at $0$, so $g(t) - h(t)$ changes sign on $[0, T_0]$ at most once, from positive to negative. Equal integrals give $\beta_i \le \frac{1}{V} \int_0^{T_0} t h(t)\, dt = \frac{T_0}{r+1} = \frac{rV}{(r+1)A}$. For the second inequality, coning to $0 \in K$ implies $g(t)/t^{r-1}$ is nonincreasing on $(0, T]$; comparing with the density $\frac{r}{T^r} t^{r-1}$ yields $\beta_i \le \frac{rT}{r+1}$.
\end{proof}

\begin{corollary}[Pointwise weight-product bound]
\label{cor:a0a1}
Let $Y = (G = 0) \subset \PP(c_0, \dots, c_{r+1})$ be an integral normal weighted hypersurface of dimension $r \ge 1$ and degree $D$, let $H_Y := \OO_Y(1)$, and let $p \in Y$ be a point at which $Y$ is locally quasi-smooth \textup{(}the affine cone is smooth along the line over $p$\textup{)}, with ramification boundary $\Delta_Y$ along the quotient map from a smooth slice $z_j = 1$ with $z_j(p) \neq 0$. For any coordinate $z_k$ \textup{(}$k \neq j$\textup{)} such that $\frac{\partial G}{\partial z_k}(p) \neq 0$,
\begin{equation}
\label{eq:pointwise-a0a1}
  \delta_p(Y, \Delta_Y; H_Y) \ge \frac{(r + 1) c_k}{D} \min_{l \neq j, k} c_l.
\end{equation}
In particular, under the hypotheses of Theorem~\ref{thm:main}, for any $p \in X$, any $z_j(p) \neq 0$, and any $k \neq j$ with $\frac{\partial F}{\partial z_k}(p) \neq 0$,
\begin{equation}
\label{eq:X-pointwise}
  \delta_p(X; H) \ge \frac{N a_k}{d} \min_{l \neq j, k} a_l, \qquad \delta(X; H) \ge \frac{N a_0 a_1}{d}.
\end{equation}
\end{corollary}

\begin{proof}
Write $w_1, \dots, w_r$ for the $r$ weights $\{c_l : l \neq j, k\}$. Replace $z_j$ by $h^{c_j}$ with $\wt(h) = 1$. At $h = 1$ we recover the smooth slice $z_j = 1$, so the pullback of $Y$ is smooth at a chosen lift $q$ of $p$ and passes through a unique irreducible component. Its normalization $\sigma \colon Z \to Y$ is finite surjective of degree at most $c_j$, satisfies $K_Z = \sigma^*(K_Y + \Delta_Y)$ near $q$, and $M := \sigma^* H_Y$ satisfies $M^r \le c_j H_Y^r = D / (c_k \prod_{i=1}^r w_i)$.

Eliminating $z_k$ at $q$ and homogenizing the translated parameters on $h = 1$ with $h$ produces (after taking sufficiently divisible powers) the vertices $0$ and $\mathbf{e}_i / w_i$ ($1 \le i \le r$) in the Okounkov body of $M$ at $q$. Its $i$-th coordinate face has volume at least $\bigl((r-1)! \prod_{i' \neq i} w_{i'}\bigr)^{-1}$, so~\eqref{eq:barycentre-bounds} gives $\beta_i \le D / \bigl((r + 1) c_k w_i\bigr)$. Applying~\eqref{eq:delta-barycentre} and Proposition~\ref{prop:finite-comp} yields~\eqref{eq:pointwise-a0a1}. For $X$, well-formedness gives $\Delta_X = 0$, and the weighted Euler identity together with quasi-smoothness ensures some $k \neq j$ has $\frac{\partial F}{\partial z_k}(p) \neq 0$, yielding~\eqref{eq:X-pointwise}.
\end{proof}

\subsection{Surface estimates}

\begin{lemma}[Surfaces]
\label{lem:surfaces}
Let $S$ be a normal projective surface smooth at $q \in S$, and let $M$ be a big and nef $\QQ$-Cartier class on $S$ with $V := M^2 > 0$. Either of the following hypotheses implies $\delta_q(S; M) \ge 3/V$:
\begin{enumerate}
  \item There exist effective $\QQ$-divisors $\simQ M$, each restricting to an integral Cartier divisor in a neighborhood of $q$, whose local common zero set near $q$ is $\{q\}$.
  \item A local equation of $S$ in rational coordinates $u, v, z$ regular near $q$ contains the line $C = (u = v = 0)$ with parameter $z$; in a common local trivialization of $M$ near $q$, $u$ and $v$ represent sections of $M$ allowing all homogeneous products $u^i v^{m-i}$ of sufficiently divisible degree $m$ as global sections in $H^0(S, mM)$; and the first-order equation along $C$ is
  \[
    u f(z) + v g(z) = 0, \qquad \gcd(f, g) = 1, \qquad h := \max(\deg f, \deg g) \ge 2.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Assume first that $M$ is ample. Let $\pi \colon \widetilde{S} \to S$ be the blow-up of $q$ with exceptional curve $C$. Then $\pi^* M - C$ is nef: indeed $(\pi^* M - C) \cdot C = 1$, and for any curve through $q$, picking one of the given divisors avoiding its generic point gives an effective $\QQ$-divisor $E \simQ M$ with $\mult_q(E) \ge 1$ (since $E$ is integral Cartier near $q$), so $(\pi^* M - C) \cdot D' \ge 0$ on the strict transform $D'$. Thus $\pi^* M - tC$ is ample for all $0 < t < 1$. For any $z \in C$, sufficiently divisible multiples of $\pi^* M - tC$ for rational $t \in (0, 1)$ restrict surjectively to $C$, so the Okounkov body $K$ of $\pi^* M$ for $(C, z)$ (of area $V/2$) contains $\{0 \le y \le x \le 1\}$. By~\eqref{eq:barycentre-bounds} with base $[0, 1] \times \{0\}$, we get $\beta_y \le V/3$. The vertical segment $\{1\} \times [0, 1]$ spans two disjoint-interior triangles inside $K$ with $(0, 0)$ and a rightmost point, giving $\frac{1}{2} x_{\max} \le V/2$, so $x_{\max} \le V$ and $\beta_x \le 2V/3$ by~\eqref{eq:barycentre-bounds}.

Fix a divisorial valuation $v$ with $q \in c_S(v)$ and choose $z \in c_{\widetilde{S}}(v) \cap C$. Adapt a basis of $H^0(\widetilde{S}, m \pi^* M)$ to $v$ and $\ord_C$, and write its pulled-back basis divisor as $c_m C + \Gamma_m$. Then $c_m \to \beta_x$ and $\limsup \ord_z(\Gamma_m|_C) \le \beta_y$, since adapting each $\ord_C$-layer to $\ord_z$ can only increase total order at~$z$. For $0 < \lambda < 3/V$ and $m \gg 0$, we have $\lambda c_m < 2 = A_S(C)$ and $\lambda \ord_z(\Gamma_m|_C) < 1$. Inversion of adjunction~\cite{Kaw07} and the blow-up formula $K_{\widetilde{S}} = \pi^* K_S + C$ give
\[
  A_S(v) = A_{\widetilde{S}}(v) + v(C) \ge 2 v(C) + \lambda v(\Gamma_m) \ge \lambda S_m(M; v).
\]
Passing to $m \to \infty$ and $\lambda \to 3/V$ proves the ample case. If $M$ is only big and nef, add a small positive rational multiple of a very ample divisor avoiding $q$ and take limits (for fixed $v$, volumes are continuous and integration is supported in the bounded interval for adding one full copy).

(ii) Use the flag $(C, q)$ with Okounkov body $K \subset \RR_{\ge 0}^2$ of area $V/2$. Passing to the minimal resolution $\widetilde{S} \to S$ (an isomorphism near $q$), the big and nef pullback $\widetilde{M}$ has trivial negative part in its Zariski decomposition, so $(0, 0) \in K$ by~\cite[Theorem~6.4]{LM09}. Since $\gcd(f, g) = 1$, one of $u, v$ is a local equation for $C$ at $q$, giving $(1, 0) \in K$.

Along the affine line $\AAf^1_z$, choosing polynomials $a, b$ with $af + bg = 1$ gives a conormal generator $\eta = bu - av$ in which $u \equiv g(z)\eta$ and $v \equiv -f(z)\eta \pmod{\mathcal{I}_C^2}$. Consider the $h(m+1)$ rational functions $u^i v^{m-i} z^j$ ($0 \le i \le m$, $0 \le j < h$). Their order-$m$ coefficients $(-1)^{m-i} g^i f^{m-i} z^j$ are linearly independent over $\CC$: both $f$ and $g$ are nonzero (as $\gcd(f, g) = 1$ and $h \ge 2$), the rational map $f/g$ has degree $h$, so $1, z, \dots, z^{h-1}$ are linearly independent over $\CC(f/g)$. Hence these $h(m+1)$ polynomials span all polynomials of degree at most $hm + h - 1$, yielding a linear combination $P_m$ with order $hm + h - 1$ at $q$ along $C$.

By bigness of $M$ and Kodaira's lemma, fix a nonzero section $\sigma \in H^0(S, cM)$ (for sufficiently divisible $c$) such that every $\sigma z^j$ ($0 \le j < h$) is regular. Then $\sigma P_m \in H^0(S, (m+c)M)$ for sufficiently divisible $m$. Since $\nu_{(C, q)}(\sigma)$ is fixed, dividing by $m + c$ and letting $m \to \infty$ yields $(1, h) \in K$. The horizontal base $[0, 1] \times \{0\}$ gives $\beta_2 \le V/3$ by~\eqref{eq:barycentre-bounds}, and the vertical segment $\{1\} \times [0, h]$ spans two triangles of combined area $\frac{1}{2} h t_{1, \max} \le V/2$, giving $t_{1, \max} \le V/h$ and $\beta_1 \le \frac{2V}{3h} \le \frac{V}{3}$ since $h \ge 2$. Applying~\eqref{eq:delta-barycentre} yields $\delta_q(S; M) \ge 3/V$.
\end{proof}

\section{Projection to ordinary projective space}
\label{sec:projection}

\subsection{The common cutting procedure}

\begin{proposition}
\label{prop:common-cutting}
Let $Z$ be a normal projective $n$-fold \textup{(}$n \ge 2$\textup{)} with a dominant rational map $\phi \colon Z \dashrightarrow \PP^n$ and degree-one class $M$ satisfying either:
\begin{enumerate}
  \item $M$ is ample $\QQ$-Cartier, $\phi$ is defined off a finite set, and hyperplanes in $\PP^n$ pull back to effective $\QQ$-divisors $\simQ M$ \textup{(}integral Cartier on the domain of $\phi$\textup{)}; or
  \item $\phi$ is a morphism and $M = \phi^* \OO_{\PP^n}(1)$ is big and semiample Cartier.
\end{enumerate}
Fix a smooth point $q$ in the domain of $\phi$. Assume that near $q$, $Z$ has a hypersurface equation in base coordinates $w_1, \dots, w_n$ \textup{(}with $w(q) = 0$\textup{)} and a fiber variable $z$, that the fiber over $w = 0$ has dimension at most $1$, and that either the fiber is locally isolated at $q$, or $Z$ contains the entire affine line $(w = 0)$ along which the transverse partial derivatives are polynomials in $z$ with no common zero in $\CC$ and maximum degree $h \ge 2$. Then for every $D_0 \ge \max\{1, M^n\}$,
\begin{equation}
\label{eq:common-cut}
  \delta_q(Z; M) \ge \frac{n + 1}{D_0}.
\end{equation}
\end{proposition}

\begin{proof}
For $n = 2$, this is Lemma~\ref{lem:surfaces}. Assume $n \ge 3$ and take $n - 2$ general hyperplanes in $\PP^n$ through $w = 0$, successively closing and normalizing the inverse images. Before each cut the dimension is $r \ge 3$, and the base locus $B_r$ consists of part of the fiber and possibly finitely many indeterminacy points (with finite preimages on normalizations), so $\codim_{Z_r}(B_r) \ge 2$ and there is no fixed divisor. Projecting further from $0 \in \PP^r$ gives a dominant morphism $Z_r \setminus B_r \to \PP^{r-1}$ ($r - 1 \ge 2$). By~\cite[Theorem~1.8]{PS22}, outside hyperplanes containing the images of finitely many exceptional divisors and a remaining bad locus of dimension at most $1$, a general hyperplane $H \subset \PP^{r-1}$ has irreducible inverse image. Generic smoothness gives generic reducedness, and a general hyperplane through $0 \in \PP^r$ still meets the dense open image of $\phi_r$ densely, so the next projection is dominant. The closure $P_r$ is a prime divisor satisfying $P_r \simQ M_r$ in case~(i) and $P_r \sim M_r$ in case~(ii), since no divisors can be added outside the domain of definition.

The base differentials have rank at least $n - 1$ on $T_q Z$, so every cut is smooth at $q$. In the line case, homogenizing all transverse partials to degree $h$ gives a base-point-free system on $\PP^1$ (including at infinity), so two general combinations have no common zeros on $\PP^1$ and retain maximum degree $h$. Hence each cut is smooth along the affine line (its normalization is an isomorphism along the line), and the final surface $S$ satisfies Lemma~\ref{lem:surfaces}(ii). In the locally isolated case, the pencil of base lines satisfies Lemma~\ref{lem:surfaces}(i). In both cases $M_S^2 = M^n$ by the projection formula. Applying Lemma~\ref{lem:surfaces} and then Lemma~\ref{lem:cut}(i) successively for $r = 3, \dots, n$ (using $D_0 \ge 1$) proves~\eqref{eq:common-cut}.
\end{proof}

\subsection{\'Etale base-weight reduction and points away from $P_b$}

\begin{lemma}
\label{lem:weight-reduction}
On $\PP_{\mathrm{base}} = \PP(c_0, \dots, c_n)$ with coordinates $(z_0, \dots, z_n)$, fix an index $j$ and a point $p$ on the slice $z_j = 1$ with coordinates $p_i = z_i(p)$ \textup{(}$i \neq j$\textup{)}. Define $\Phi \colon \PP^n \to \PP_{\mathrm{base}}$ in weight-one coordinates $(\xi, w_i\, (i \neq j))$ by $z_j = \xi^{c_j}$ and, for $i \neq j$,
\[
  z_i = p_i \xi^{c_i} + w_i \xi^{c_i - 1} + w_i^{c_i} \quad (c_i > 1), \qquad
  z_i = p_i \xi + w_i \quad (c_i = 1).
\]
Then $\Phi$ is a finite surjective morphism of degree $\prod_{i=0}^n c_i$ with $\Phi^* \OO_{\PP_{\mathrm{base}}}(m) \cong \OO_{\PP^n}(m)$ for sufficiently divisible $m$, and on $\xi = 1$ it sends $w = 0$ to $p$ and is \'etale over the slice $z_j = 1$ at $w = 0$.
\end{lemma}

\begin{proof}
Setting all $z_i = 0$ forces $\xi = 0$ and then $w_i = 0$ for all $i \neq j$, so $\Phi$ is base-point-free. On $\xi = 1$ the equations are monic in each $w_i$, so $\Phi$ is finite, and comparing $\OO(1)^n$ gives $\deg(\Phi) = \prod_{i=0}^n c_i$. The Jacobian on $\xi = 1$ is diagonal with entries $1 + c_i w_i^{c_i - 1}$ (or $1$), equal to $1$ at $w = 0$, proving \'etaleness.
\end{proof}

\begin{proposition}
\label{prop:away-vertex}
Under the hypotheses of Theorem~\ref{thm:main}, let $b > 1$ with a chosen weight-$b$ coordinate $t$ and coordinate point $P_b$. If $b \mid d$, first arrange $P_b \notin X$ by a graded coordinate change. Then for every $p \in X$ with $p \neq P_b$,
\begin{equation}
\label{eq:away-vertex}
  \delta_p(X; H) \ge \frac{N b}{d}.
\end{equation}
\end{proposition}

\begin{proof}
If $b \mid d$ and initially $P_b \in X$, quasi-smoothness gives a variable of weight a positive multiple of $b$---hence $b$---times a power of $t$. A linear change of basis among the weight-$b$ variables produces a nonzero $t^{d/b}$ term, arranging $P_b \notin X$. If $b \nmid d$, write $d = kb + e$ with $0 < e < b$. Quasi-smoothness forces the coefficient of $t^k$ to contain a linear term of weight $e$; since $d > b + e$ by~\eqref{eq:d-gt-sum}, we have $k \ge 2$. Taking this entire coefficient as a new coordinate $x$ defines a graded automorphism putting $F$ in the form $F = x t^k + \sum_{j=1}^k t^{k-j} G_j(x, y)$.

Fix $p \in X$ with $p \neq P_b$. Choose a nonzero base coordinate $z_j$ at $p$ and apply Lemma~\ref{lem:weight-reduction} to all weights other than $t$, obtaining a finite morphism $\widetilde{\Phi} \colon \PP(1^{n+1}, b) \to \PP$ of degree $\prod_{l \neq n+1} a_l$ that is \'etale over the slice $z_j = 1$ along the entire fiber $w = 0$. The pullback $\widetilde{\Phi}^{-1}(X)$ is smooth at a chosen lift $q$ of $p$, hence passes through a unique irreducible component $Y_0$. Its normalization $\sigma \colon Z \to X$ is finite surjective with $K_Z = \sigma^* K_X$ near $q$, and $M := \sigma^* H$ is ample $\QQ$-Cartier with $M^n \le d/b$. Note $d/b > 1$ by~\eqref{eq:d-gt-sum}. Only the $t$-axis can contribute indeterminacy points to $Z \dashrightarrow \PP^n$, and every affine fiber has dimension at most~$1$.

If a whole affine line occurs over $w = 0$, a pure power of $t$ is impossible, so $b \nmid d$ and $x(p) = 0$ (hence $x \neq z_j$, with nonzero pullback differential at $w = 0$). Since $\widetilde{\Phi}^{-1}(X)$ is smooth along the entire line $w = 0$ and its $t$-derivative vanishes there, its transverse partials have no common zero in $\CC$ and maximum degree $k \ge 2$. Smoothness also prevents any other component from meeting the line $w = 0$, so in $\CC[w, t]$ any other factor of $\widetilde{\Phi}^* F$ restricts to a nonzero constant along $w = 0$. Thus the transverse partials of the defining equation $F_0$ of $Y_0$ differ only by a nonzero scalar: they retain no common zero and maximum degree $k \ge 2$, which in particular forces $F_0$ to depend on $t$ (so $Z \dashrightarrow \PP^n$ is dominant). For a finite affine fiber, dominance is automatic. Applying Proposition~\ref{prop:common-cutting}(i) with $D_0 = d/b$ and descending via Proposition~\ref{prop:finite-comp} gives $\delta_p(X; H) \ge Nb/d$.
\end{proof}

\section{The graph over the largest-weight point}
\label{sec:graph}

\subsection{Normal form and the two fiber charts}

\begin{setup}
\label{setup:vertex}
We treat centers containing $P_b$ under either of the following situations:
\begin{enumerate}
  \item $b > 1$ and $b \nmid d$, keeping the coordinates $x, t$ from Proposition~\ref{prop:away-vertex}; or
  \item $b = 1$, choosing any point of $X$ as $P_b$, a coordinate $t$ nonzero at $P_b$, and a nonzero linear form $x$ as the coefficient of $t^{d-1}$ (by smoothness at $P_b$), with $k := n \ge 2$ and $e := 1$.
\end{enumerate}
Write the remaining $n$ coordinates as $y = (y_1, \dots, y_n)$ with weights $u = (u_1, \dots, u_n)$. Then
\begin{equation}
\label{eq:normal-form}
  F = x t^k + \sum_{j=1}^k t^{k-j} G_j(x, y), \qquad \wt(t, x, y_1, \dots, y_n) = (b, e, u_1, \dots, u_n),
\end{equation}
with $d = kb + e$, $\deg G_j = jb + e$, and $1 \le e \le b$. The index-one relation gives
\begin{equation}
\label{eq:B-identity}
  B := \sum_{i=1}^n u_i = (k - 1)b + 1, \qquad 2 \le k \le n,
\end{equation}
where $k \le n$ follows from $(k-1)b + 1 = B \le nb$. Set $g := \gcd(u_1, \dots, u_n)$. Then $\gcd(b, g) = 1$ since $g \mid (k-1)b + 1$, and ambient well-formedness gives $\gcd(e, g) = 1$.
\end{setup}

Compactify the $t$-direction over $P := \PP(e, u_1, \dots, u_n)$. Over nonzero base vectors $(x, y)$, take $\PP^1$ with coordinates $t$ and $s = 1/t$, letting the weighted $\CC^\times$-action on the base act on $t, s$ with weights $b, -b$. Use~\eqref{eq:normal-form} on the finite $t$-chart and
\begin{equation}
\label{eq:s-chart}
  x + s G_1(x, y) + \dots + s^k G_k(x, y) = 0
\end{equation}
on the $s$-chart, and let $W$ be the coarse quotient (covered by setting one base coordinate equal to $1$ at a time and quotienting by the residual cyclic group). The finite $t$-chart is $X \setminus \{P_b\}$. At $s = 0$ we have $x = 0$ and some $y_j \neq 0$; on $y_j = 1$ the partial with respect to $x$ at $s = 0$ is $1$, while on $s \neq 0$ we recover the smooth slice $y_j = 1$ of $X$. Hence every pre-quotient chart $y_j = 1$ is smooth, $W$ is normal, and no component is contained in $s = 0$. Write $E := (s = 0)_{\mathrm{red}} \cong \PP(u_1, \dots, u_n)$ and set
\[
  L := \rho^* \OO_P(1), \qquad D := \frac{1}{g} E, \qquad \Delta := \left(1 - \frac{1}{g}\right) E,
\]
in the diagram
\[
\begin{tikzpicture}[>=Stealth, baseline=(current bounding box.center)]
  \node (W) at (0, 1.3) {$W$};
  \node (X) at (-1.75, 0) {$X$};
  \node (P) at (1.75, 0) {$P = \PP(e, u_1, \dots, u_n)$};
  \draw[->] (W) -- node[above left, font=\small] {$\pi$} (X);
  \draw[->] (W) -- node[above right, font=\small] {$\rho$} (P);
  \draw[->, dashed] (X) -- (P);
\end{tikzpicture}
\]
where $\OO_P(1)$ is defined via sufficiently divisible multiples. The morphism $\rho \colon W \to P$ is proper by the closed projective equations on the affine base charts. The map $\pi \colon W \to X$ contracts $E$ to $P_b$ and is regular since denominators $t^\ell$ in degree-zero monomials on $t \neq 0$ become factors $s^\ell$. Thus $(\pi, \rho) \colon W \to X \times P$ is proper and birational onto the closed graph with finite fibers, so $W$ is the normalization of the graph and is projective. Since the generic base stabilizer is trivial and~\eqref{eq:normal-form} has degree $k$ in $t$ with distinct generic roots in characteristic zero, $\deg(\rho) = k$ and
\begin{equation}
\label{eq:L-volume}
  L^n = \frac{k}{e \prod_{i=1}^n u_i}, \qquad \frac{L^n}{H^n} = \frac{kb}{d}.
\end{equation}

\subsection{Ramification, discrepancies, and the $L$-bound}

\begin{lemma}
\label{lem:discrepancies}
In Set-up~\ref{setup:vertex}, on each smooth chart $y_j = 1$ of $W$, $(s = 0)$ is the pullback of $D$ with ramification boundary $\Delta$, and the quotient map is unramified in codimension one at every other prime divisor. For every divisorial valuation $v$ over $X$ with $P_b \in c_X(v)$, one has $c_W(v) \cap E \neq \varnothing$; setting $A := A_{W, \Delta}(v)$ and $z := v(D)$ gives $0 \le z \le A$ and
\begin{equation}
\label{eq:discrep-and-vX}
  A_X(v) = A + \left(\frac{B}{b} - 1\right) z, \qquad
  v_X(f) = v_L(f) + \frac{m}{b}\, z \quad (0 \neq f \in R_m),
\end{equation}
where $m$ is sufficiently divisible and $v_L(f)$ is the \textup{(}possibly negative\textup{)} order of $f$ as a rational section of $mL$.
\end{lemma}

\begin{proof}
At the generic point of $E$, the stabilizer $\mu_g$ acts faithfully on $s$ with weight $-b$ (since $\gcd(b, g) = 1$), so $D = E/g$ pulls back to $(s = 0)$ and $\Delta$ is the ramification boundary. Every other prime divisor meets $X \setminus \{P_b\}$, where the chart is unramified in codimension one by well-formedness. Properness of $\pi$ gives $c_W(v) \cap E \neq \varnothing$, and log canonicity of $(W, \Delta + D)$ near $E$ (via the smooth chart with $s = 0$) yields $0 \le z \le A$.

For the first formula in~\eqref{eq:discrep-and-vX}, set $s = r^b$ on the chart $y_j = 1$. On the smooth slice $t' = 1$ of $X$, the coordinates become $y'_j = r^{u_j}$, $y'_i = r^{u_i} y_i$ ($i \neq j$), and $x' = r^e x$. The $y'_i$ are regular parameters at the slice origin, and their volume form pulls back with order $B - 1$ along $r = 0$ (leading Jacobian coefficient $\pm u_j$). Because $(r = 0)$ restricts to $bg \ord_E$ on $\CC(W)$ and the original slice is unramified in codimension one over $X$, the discrepancy formula gives $bg A_X(E) = B$. Since $A_{W, \Delta}(E) = 1/g$ and $\pi$ is an isomorphism off $E$, compatible canonical divisors satisfy $K_W + \Delta = \pi^* K_X + (B/b - 1)D$. Pulling back to a model carrying $v$ yields the first identity.

For the second identity, take $m$ divisible by all weights. On $t \neq 0$, $t^{m/b}$ trivializes $mH$, while on $y_j \neq 0$, $y_j^{m/u_j}$ trivializes $mL$. Their quotient $y_j^{m/u_j} / t^{m/b} = s^{m/b} y_j^{m/u_j}$ has divisor $\frac{m}{b} D$ near $E \cap \{y_j \neq 0\}$, giving $v_X(f) = v_L(f) + \frac{m}{b} z$.
\end{proof}

\begin{proposition}
\label{prop:graph-L}
In Set-up~\ref{setup:vertex}, every divisorial valuation $v$ whose center on $W$ meets $E$ satisfies
\begin{equation}
\label{eq:graph-L}
  S_L(v) \le \frac{k}{N}\, A_{W, \Delta}(v).
\end{equation}
\end{proposition}

\begin{proof}
Choose $p \in c_W(v) \cap E$ and a coordinate $y_j$ nonzero at $p$. Apply Lemma~\ref{lem:weight-reduction} on the base chart $y_j = 1$ of $P$ to obtain $\Phi_P \colon \PP^n \to P$. Pulling back the weighted $\PP^1$-bundle gives a hypersurface $\widetilde{W} \subset \PP_{\PP^n}(\OO \oplus \OO(b))$ of fiber degree $k$, whose map to $W$ is proper with finite fibers (since $\Phi_P$ is finite and on each fiber one quotients by a finite group). At the chosen lift $q = (w = 0, s = 0)$, this map factors through an \'etale neighborhood of the smooth chart $y_j = 1$ of $W$, so $\widetilde{W}$ is smooth at $q$ and passes through a unique irreducible component $Z_0$. Its normalization $\sigma \colon Z \to W$ satisfies $K_Z = \sigma^*(K_W + \Delta)$ near $q$, and $M := \sigma^* L$ is pulled back from $\OO_{\PP^n}(1)$ with $M^n \le k$.

If a whole fiber $\PP^1$ occurs over $w = 0$, then $x, G_1, \dots, G_k$ vanish at $p$. The transverse partials of~\eqref{eq:s-chart} along $w = 0$ have degree at most $k$ in $s$, with nonzero constant vector from $dx$ and nonzero $s^k$-coefficient $dG_k|_p$ (since at $t = 0$ the fiber derivative $\partial F / \partial t = G_{k-1}(p)$ vanishes, so smoothness of the slice forces $dG_k|_p \neq 0$). At every finite $s \neq 0$, smoothness of the slice excludes common zeros. Just as in Proposition~\ref{prop:away-vertex}, smoothness of $\widetilde{W}$ along the entire affine line $w = 0, s \in \AAf^1$ implies that no other component meets it, so the defining equation of $Z_0$ retains the same transverse partials up to a nonzero scalar, has maximum degree $k \ge 2$, and depends on $s$ (ensuring $Z \to \PP^n$ is dominant). For a finite fiber, dominance is automatic. Applying Proposition~\ref{prop:common-cutting}(ii) with $D_0 = k$ and descending via Proposition~\ref{prop:finite-comp} gives~\eqref{eq:graph-L}.
\end{proof}

\section{The pole filtration}
\label{sec:pole}

\subsection{Pole layers and asymptotic moments}

Keep Set-up~\ref{setup:vertex}. For sufficiently divisible $m$, put $h_m := \dim R_m$ and view elements of $R_m$ as rational sections of $mL$ on $W$. Let $V_i \subseteq R_m$ be the subspace of pole order at most $i$ along $s = 0$ before quotienting. By~\eqref{eq:discrep-and-vX} or by monomials, $V_0 \subseteq V_1 \subseteq \dots \subseteq V_{m/b} = R_m$.

\begin{proposition}
\label{prop:pole-layers}
In Set-up~\ref{setup:vertex}, for sufficiently divisible $m$,
\begin{equation}
\label{eq:pole-layers}
  V_0 = H^0(W, mL), \qquad
  V_i / V_{i-1} \cong \CC[y_1, \dots, y_n]_{m - bi} \quad (1 \le i \le m/b).
\end{equation}
In particular, the $i$-th layer vanishes whenever $g \nmid (m - bi)$.
\end{proposition}

\begin{proof}
Outside $E$, $\pi$ is an isomorphism identifying $H$ and $L$. A section without a pole at the generic point of $E$ extends to $W$ by normality; conversely, any section in $H^0(W, mL)$ extends across the codimension $n \ge 2$ point $P_b$ on $X$. This gives $V_0 = H^0(W, mL)$.

For $i \ge 1$, solve~\eqref{eq:s-chart} recursively in $\CC[y][[s]]$ as $x = \sum_{\nu \ge 1} s^\nu X_\nu(y)$ with $X_\nu \in \CC[y]_{e + \nu b}$ (each step divides only by~$1$, and homogeneity gives the degree). Substituting $t = s^{-1}$ and $x = \sum_{\nu \ge 1} s^\nu X_\nu(y)$ into $f \in V_i$ kills $(F)$ identically and sends $f$ to the coefficient of $s^{-i}$ in $\CC[y]_{m - bi}$, with kernel $V_{i-1}$ (evaluating a fixed-degree polynomial at $y_j = 1$ is injective because the remaining exponents determine $\alpha_j$). Surjectivity is realized by $t^i P(y) \in V_i$ for any $P(y) \in \CC[y]_{m - bi}$.
\end{proof}

\begin{lemma}
\label{lem:moments}
Write $p_\ell := \dim \CC[y]_\ell$, $\ell_i := m - bi$, and $a := e/d$. With all sums running over $1 \le i \le m/b$, as $m \to \infty$ through sufficiently divisible integers,
\begin{equation}
\label{eq:moments}
  \frac{\dim V_0}{h_m} \longrightarrow 1 - a, \qquad
  \frac{\sum_{i \ge 1} \ell_i p_{\ell_i}}{m h_m} \longrightarrow \frac{a n}{N}, \qquad
  \frac{\sum_{i \ge 1} \sum_{u \cdot \alpha = \ell_i} \alpha_j}{m h_m} \longrightarrow \frac{a}{N u_j}.
\end{equation}
\end{lemma}

\begin{proof}
The generating functions for the total dimension of the positive layers and for the sum of their $j$-th exponents are
\[
  P(T) = \frac{T^b}{(1 - T^b) \prod_{k=1}^n (1 - T^{u_k})}, \qquad
  P(T)\, \frac{T^{u_j}}{1 - T^{u_j}}.
\]
Because $\gcd(b, g) = 1$, no root of unity $\zeta \neq 1$ annihilates all denominator factors simultaneously, so only $T = 1$ has a pole of the highest order ($n + 1$ and $n + 2$, respectively). Extracting leading coefficients at $T = 1$ and dividing by $m h_m \sim \frac{d}{n!\, be \prod_k u_k} m^{n+1}$ from~\eqref{eq:basic-geometry} yields the third limit. Multiplying by $u_j$ and summing over $j$ gives the second; the first follows both from $P(T)$ and from~\eqref{eq:L-volume}.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=1.0]
  \begin{scope}[xshift=-4.9cm, yshift=0.55cm]
    \fill[blue!65!black] (0, 0) rectangle (3.636, 0.36);
    \fill[red!75!black] (3.636, 0) rectangle (4.0, 0.36);
    \draw[thick] (0, 0) rectangle (4.0, 0.36);
    \node[above, font=\small\bfseries, text=blue!65!black] at (1.82, 0.42) {$10/11$};
    \node[above, font=\small\bfseries, text=red!75!black] at (3.82, 0.42) {$1/11$};
    \node[below, font=\small] at (1.82, -0.06) {$i = 0$};
    \node[below, font=\small] at (3.82, -0.06) {$i > 0$};
  \end{scope}

  \begin{scope}[xshift=0.8cm, yshift=-0.25cm]
    \fill[blue!12]
      (0, 0) -- plot[domain=0:1, samples=60] ({4.0*\x}, {2.4*(1-\x)^3}) -- (4.0, 0) -- cycle;
    \draw[thick, blue!65!black]
      plot[domain=0:1, samples=60] ({4.0*\x}, {2.4*(1-\x)^3});
    \draw[->] (-0.15, 0) -- (4.45, 0);
    \draw[->] (0, -0.1) -- (0, 2.75);
    \draw[dashed, red!75!black, thick] (0.8, 0) -- (0.8, {2.4*(0.8)^3});
    \draw (0.8, 0.06) -- (0.8, -0.06) node[below, font=\small\bfseries, text=red!75!black] {$1/5$};
    \draw (4.0, 0.06) -- (4.0, -0.06) node[below, font=\small] {$1$};
    \node[below left, font=\small] at (0, 0) {$0$};
    \node[left, font=\small] at (0, 2.4) {$4$};
    \node[font=\small, text=blue!65!black] at (2.25, 1.45) {$4(1 - r)^3$};
    \node[below, font=\small] at (2.45, -0.12) {$r = 5i/m$};
  \end{scope}
\end{tikzpicture}
\caption{The pole filtration for $X_{11} \subset \PP(1^3, 2, 2, 5)$. Left: limiting proportions of sections. Right: conditional on $i > 0$, $r = 5i/m$ has density $4(1-r)^3$ and mean $1/5$.}
\label{fig:pole-X11}
\end{figure}

\begin{example}
\label{ex:ramified-surface}
Consider $X_{12} = (x t^2 + x^6 + y_1^4 + y_2^4 = 0) \subset \PP(2, 3, 3, 5)_{x, y_1, y_2, t}$. The partials vanish together only at the origin, and the unique line of nontrivial stabilizers $\{x = t = 0\}$ meets $X_{12}$ in four points, so $X_{12}$ is integral, well-formed, and quasi-smooth. Here $b = 5$, $e = 2$, $g = 3$, $D = E/3$, and $A_X(E) = 6/15$. When $30 \mid m$, only positive layers with $3 \mid i$ are nonzero; their combined asymptotic proportion is $1/6$, consistent with $L^2/H^2 = (1/9)/(2/15) = 5/6$.
\end{example}

\subsection{Vanishing in positive layers}

\begin{lemma}[Vanishing in positive layers]
\label{lem:positive-layers}
In Set-up~\ref{setup:vertex}, let $v$ be a divisorial valuation with $P_b \in c_X(v)$, and choose a basis of $R_m$ adapted to $v$ and $(V_i)$. Choose a smooth chart $y_j = 1$ at a point of $c_W(v) \cap E$, and lift $v$ to $v'$ centered through a chosen lift $\tilde{p}$ of that point with $v'|_{\CC(W)} = r v$. For the basis elements $f_{i, l}$ in positive layers \textup{(}$i \ge 1$\textup{)}, write on $y_j = 1$
\[
  \widehat{f}_{i, l} := s^i (f_{i, l} / y_j^{m/u_j}), \qquad
  \Gamma_m := \frac{1}{m h_m} \sum_{i \ge 1, l} \Div(\widehat{f}_{i, l}).
\]
Then
\begin{equation}
\label{eq:positive-layers}
  \limsup_{m \to \infty} \frac{1}{r}\, v'(\Gamma_m) \le \frac{a}{N}\,(A - z).
\end{equation}
\end{lemma}

\begin{proof}
Every $\widehat{f}_{i, l}$ is regular on the smooth chart $y_j = 1$ and none vanishes identically on $s = 0$. By Proposition~\ref{prop:pole-layers}, the restrictions $\{\widehat{f}_{i, l}|_{s=0}\}_l$ in layer $i$ form a basis of $E_i := \CC[y]_{\ell_i}|_{y_j = 1}$ (evaluation at $y_j = 1$ is injective in fixed weight $\ell_i$).

At any point $q_0 \in (s = 0) \cong \AAf^{n-1}$, let $w$ be a divisorial valuation on $(s = 0)$ centered through $q_0$, and use the translated coordinates $\tilde{y}_{l'} := y_{l'} - y_{l'}(q_0)$ ($l' \neq j$) as regular parameters at $q_0$. In each nonempty layer $E_i$ (of dimension $d_i = p_{\ell_i}$), replace $\{\widehat{f}_{i, l}|_{s=0}\}$ by a basis $\{g_{i, 1}, \dots, g_{i, d_i}\}$ simultaneously adapted to $w$ and to lexicographic first exponents $\gamma^{(1)} <_{\mathrm{lex}} \dots <_{\mathrm{lex}} \gamma^{(d_i)}$; total $w$-order can only increase. Form the $d_i \times d_i$ matrix $M_i$ whose rows are indexed by the original monomials $\prod_{l' \neq j} y_{l'}^{\alpha_{l'}}$ ($u \cdot \alpha = \ell_i$), columns by $\gamma^{(1)}, \dots, \gamma^{(d_i)}$, and entries by the coefficients of $\tilde{y}^{\gamma^{(k)}}$ after translation. Left-multiplying $M_i$ by the invertible change-of-basis matrix into $\{g_{i, k}\}$ yields an upper triangular matrix with nonzero diagonal, so $\det(M_i) \neq 0$. A nonzero permutation term in $\det(M_i)$ matches each $\gamma^{(k)}$ bijectively with an original monomial $\alpha$; since translation can only lower exponents coordinate by coordinate, summing over layer $i$ gives $\sum_{k=1}^{d_i} \gamma^{(k)}_{l'} \le \sum_{u \cdot \alpha = \ell_i} \alpha_{l'}$ for every $l' \neq j$.

Multiplying all new restricted basis elements across all positive layers and applying~\eqref{eq:lct-first-exp} gives
\[
  w(\Gamma_m|_{s = 0}) \le K_m\, A_{s = 0}(w), \qquad
  K_m := \max_{l' \neq j} \frac{\sum_{i \ge 1} \sum_{u \cdot \alpha = \ell_i} \alpha_{l'}}{m h_m}.
\]
Because $K_m$ is independent of $w$, Kawakita's inversion of adjunction~\cite{Kaw07} (replacing $K_m$ by a slightly larger positive number and passing to the limit if needed) yields $v'(\Gamma_m) \le K_m(A_{\mathrm{chart}}(v') - v'(s))$. By Lemma~\ref{lem:discrepancies}, $A_{\mathrm{chart}}(v') = rA$ and $v'(s) = rz$, while Lemma~\ref{lem:moments} gives $\lim_{m \to \infty} K_m = \max_{l' \neq j} \frac{a}{N u_{l'}} \le \frac{a}{N}$. Dividing by $r$ and taking $\limsup$ proves~\eqref{eq:positive-layers}. (The basis changes bound only the restricted orders; the original basis on $X$ stays adapted to~$v$.)
\end{proof}

\section{Vertex estimate and proofs of Theorems~\ref{thm:main} and~\ref{thm:N-over-n}}
\label{sec:thm-A}

\subsection{The vertex estimate}

\begin{proposition}[Vertex estimate]
\label{prop:vertex}
In Set-up~\ref{setup:vertex}, every divisorial valuation $v$ centered through $P_b$ satisfies
\begin{equation}
\label{eq:vertex-bound}
  \frac{A_X(v)}{S_H(v)} \ge \min\left\{ \frac{N}{k - (k-1)a},\; \frac{NB}{kb + N - a(kb+1)} \right\} \ge \frac{N}{n}, \qquad a = \frac{e}{d}.
\end{equation}
\end{proposition}

\begin{proof}
Use the basis of $R_m$ from Lemma~\ref{lem:positive-layers}. Each basis element in $V_0 = H^0(W, mL)$ contributes $v_L(f) + mz/b$, with total $v_L$-order at most $m \dim V_0 \cdot S_m(L; v)$. By~\eqref{eq:discrep-and-vX}, each basis element $f_{i, l}$ in a positive layer $i \ge 1$ contributes
\[
  \frac{1}{r}\, v'(\widehat{f}_{i, l}) + \left(\frac{m}{b} - i\right) z = \frac{1}{r}\, v'(\widehat{f}_{i, l}) + \frac{\ell_i}{b}\, z.
\]
Summing over all basis elements, dividing by $m h_m$, and passing to the limit via~\eqref{eq:bj-convergence}, Lemma~\ref{lem:moments}, Lemma~\ref{lem:positive-layers}, and Proposition~\ref{prop:graph-L}, we obtain
\begin{align}
  S_H(v) &\le (1 - a)\left(S_L(v) + \frac{z}{b}\right) + \frac{an}{N}\, \frac{z}{b} + \frac{a}{N}(A - z) \nonumber \\
  &\le \frac{k - (k-1)a}{N}\, A + \left(1 - \frac{a(b+1)}{N}\right) \frac{z}{b}. \label{eq:SH-upper}
\end{align}

Divide $A_X(v) = A + (B/b - 1)z$ by~\eqref{eq:SH-upper}. After dividing numerator and denominator by $A > 0$, both are affine in $z/A \in [0, 1]$, and the denominator is positive at $z/A = 0$ (where it is $\frac{k - (k-1)a}{N} > 0$) and at $z/A = 1$ (where it is $\frac{kb + N - a(kb+1)}{Nb} > 0$, since $a < 1$ and $N \ge 3$). Hence the quotient lies between its endpoint values, giving the first inequality in~\eqref{eq:vertex-bound}. At $z/A = 0$ we use $k \le n$ from~\eqref{eq:B-identity}; at $z/A = 1$ we use
\[
  nB - \bigl(kb + N - a(kb + 1)\bigr) = \bigl(n(k-1) - k\bigr)b - 1 + a(kb + 1) \ge 0,
\]
since $n \ge k \ge 2$ and $a(kb + 1) = e(kb + 1)/(kb + e) \ge 1$.
\end{proof}

\subsection{Arithmetic constraints in the top-degree regime $k = n$}

To sharpen the off-vertex bound when $b > 1$, $b \nmid d$, and $k = n$, we record the structural constraints imposed by quasi-smoothness and well-formedness on the weights $u_1, \dots, u_n$.

\begin{lemma}
\label{lem:k-equals-n}
In Set-up~\ref{setup:vertex}, suppose $b > 1$, $b \nmid d$, and $k = n$ \textup{(}so $d = nb + e$ with $1 \le e < b$ and $\sum_{i=1}^n u_i = (n-1)b + 1$\textup{)}. Let $r := \#\{i : u_i = b\}$ and $s := \#\{i : u_i = e\}$. Then:
\begin{enumerate}
  \item $r \le s$ and $b \ge 3$.
  \item If $1 \le e \le b - 2$, then every $u_l \notin \{e, b\}$ satisfies
  \begin{equation}
  \label{eq:ul-lower}
    u_l \ge s(b - e) + n - s - r \ge n,
  \end{equation}
  and any two distinct $u_{l_1}, u_{l_2} \notin \{e, b\}$ satisfy $u_{l_1} u_{l_2} \ge n(b - 1) > ne$. Consequently, $a_0 a_1 \ge ne$ when $s = 0$, and $a_0 a_1 \ge \min(e^2, ne)$ when $s \ge 1$.
  \item If $n \ge 3$ and $e = 1$, then $s = r = 0$, $a_0 = 1$ is the unique unit weight, and $a_1 a_2 \ge n(b - 1) > b + \frac{1}{n}$.
  \item If $n \ge 3$ and $2 \le e \le b - 2$, then $a_0 a_2 > b + \frac{e}{n}$ and $a_1 a_2 > b + \frac{e}{n}$. Moreover, if $s \ge 2$ then $a_0 a_1 > b + \frac{e}{n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) There are $r + 1$ coordinates of weight $b$ and $s + 1$ coordinates of weight $e$. On the $(r+1)$-dimensional coordinate subspace $L_b \subset \AAf^{n+2}$ spanned by the weight-$b$ coordinates, $F$ vanishes identically since $b \nmid d$. For any coordinate $z$ of weight $w \in [1, b]$, $\deg(\partial F / \partial z) = nb + (e - w)$ is divisible by $b$ if and only if $w = e$ (since $-(b-1) < e - w < b$). Thus only the $s + 1$ partials with respect to the weight-$e$ coordinates can be nonzero on $L_b$, each a homogeneous polynomial of degree $n > 0$ on $\AAf^{r+1}$. Quasi-smoothness forces $s + 1 \ge r + 1$, i.e., $r \le s$. If $b = 2$, then $e = 1$ and $\sum u_i = 2n - 1$ forces $s = 1$ and $r = n - 1$; for $n \ge 3$ this contradicts $r \le s$, while for $n = 2$ the weights $(1, 1, 2, 2)$ with $d = 5$ have $\PP(2, 2) \subset X_5 \cap \Sing\PP$, violating well-formedness. Hence $b \ge 3$.

(ii) Since $e \neq b$, the $s$ copies of $e$ and $r$ copies of $b$ are disjoint among $\{u_1, \dots, u_n\}$, leaving $n - s - r \ge 0$ other weights $u_l \le b - 1$. Using $b - e \ge 2$ and $r \le s$,
\[
  u_l = (n - 1)b + 1 - \sum_{j \neq l} u_j \ge (n - 1)b + 1 - se - rb - (n - 1 - s - r)(b - 1) = s(b - e) + n - s - r \ge n.
\]
Similarly, for two distinct $u_{l_1}, u_{l_2} \notin \{e, b\}$,
\[
  u_{l_1} + u_{l_2} \ge b + s(b - e) + n - 1 - s - r \ge b + n - 1,
\]
and since $n \le u_{l_1}, u_{l_2} \le b - 1$, we have
\[
  u_{l_1} u_{l_2} - n(b - 1) \ge u_{l_1}(b + n - 1 - u_{l_1}) - n(b - 1) = (u_{l_1} - n)(b - 1 - u_{l_1}) \ge 0,
\]
giving $u_{l_1} u_{l_2} \ge n(b - 1) > ne$. When $s = 0$ (so $r = 0$), $b - 1 \ge u_i \ge n$ gives $b \ge n + 1$, so every pair of distinct weights has product at least $ne$. When $s \ge 1$, every pair not equal to $(e, e)$ has product at least $\min(e^2, ne)$ (since $be > e^2$, $b^2 > e^2$, $b u_l > ne$, $e u_l \ge ne$, and $u_{l_1} u_{l_2} > ne$).

(iii) From $(n - 1)b + 1 \le se + rb + (n - s - r)(b - 1)$ we obtain
\begin{equation}
\label{eq:s-r-budget}
  s(b - e) + (n - s - r) \le b - 1.
\end{equation}
When $e = 1$, $s \ge 2$ gives $2(b-1) \le b - 1$ (impossible since $b \ge 3$), and $s = 1$ gives $n - 1 - r \le 0 \implies r \ge n - 1 \ge 2 > s$, contradicting~(i). Hence $s = r = 0$. By~(ii), $a_0 = 1$, $a_1, a_2$ are the two smallest $u_i$, and $a_1 a_2 \ge n(b - 1) > b + \frac{1}{n}$.

(iv) Assume $n \ge 3$ and $2 \le e \le b - 2$. If $s \ge 2$, then~\eqref{eq:s-r-budget} gives $2(b - e) \le b - 1$, so $b \le 2e - 1$; combined with $e \le b - 2$ this forces $e \ge 3$. Hence $e^2 - (b + e/n) \ge (e - 1)^2 - e/n > 0$ and $ne - (b + e/n) > 0$, so $a_0 a_1 > b + e/n$ by~(ii).

If $s = 1$ (so $r \le 1$),~\eqref{eq:ul-lower} gives $u_l \ge b - e + n - 1 - r \ge b - e + n - 2$ for every $u_l \notin \{e, b\}$. If $e \le b/2$, then $u_l \ge b/2 + n - 2$ and $e u_l \ge 2(b/2 + n - 2) = b + 2n - 4 > b + e/n$. If $e > b/2$, then $b \ge 4$ (as $2 \le e \le b - 2$) gives $e^2 \ge \bigl(\frac{b+1}{2}\bigr)^2 > b + e/n$ and $e u_l > \frac{b}{2} n > b + e/n$. In both cases every pair except possibly $(e, e)$ has product $> b + e/n$, and since $e$ appears only twice ($s + 1 = 2$), both $a_0 a_2$ and $a_1 a_2$ exceed $b + e/n$.

If $s = 0$, order $u_1 \le u_2 \le \dots \le u_n \le b - 1$. Then $u_1 + u_2 \ge b + n - 1$ implies $u_2 \ge (b + n - 1)/2$, while $u_1 u_2 \ge n(b - 1) > b + e/n$. If $e \le u_1$, then $a_0 a_2 = e u_2 \ge 2 \cdot (b + n - 1)/2 = b + n - 1 > b + e/n$ and $a_1 a_2 = u_1 u_2 > b + e/n$; if $u_1 < e \le u_2$, then $a_0 a_2 = u_1 u_2$ and $a_1 a_2 = e u_2 > u_1 u_2$; if $e > u_2$, then $a_0 a_1 = u_1 u_2 > b + e/n$ already.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:main} and~\ref{thm:N-over-n}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The geometric assertions follow from~\eqref{eq:basic-geometry}. We first prove the bound $\frac{n(n+1)}{n^2+1} = \frac{N}{n + 1/n}$ for $n \ge 3$, and then establish the sharp bound $\frac{3}{2}$ for $n = 2$.

\medskip
\noindent\emph{Part 1: $n \ge 3$.}
Let $v$ be any divisorial valuation over $X$.
\begin{enumerate}
  \item If $b = 1$, choose a closed point of $c_X(v)$ as $P_b$. Proposition~\ref{prop:vertex} yields $A_X(v)/S_H(v) \ge N/n > N/(n + 1/n)$.
  \item If $b > 1$ and $b \mid d$, then $d < (n+2)b$, so $d \le Nb$. For $d \le nb$, Proposition~\ref{prop:away-vertex} gives $A_X(v)/S_H(v) \ge Nb/d \ge N/n$. For $d = Nb$, we have $a_0 + a_1 \ge b + 1$. Ambient well-formedness rules out $a_0 = 1$ (which forces $a_1 = \dots = a_{n+1} = b$) and $b = 2$, so $2 \le a_0 \le a_1 \le b$ and $b \ge 3$. Hence $a_0 a_1 \ge 2b - 2$, and Corollary~\ref{cor:a0a1} gives
  \[
    \delta(X; H) \ge \frac{a_0 a_1}{b} \ge \frac{2b - 2}{b} \ge \frac{4}{3} \ge \frac{N}{n} > \frac{N}{n + 1/n}.
  \]
  \item If $b > 1$ and $b \nmid d$, Proposition~\ref{prop:vertex} gives $\ge N/n$ whenever $P_b \in c_X(v)$. Otherwise $c_X(v)$ contains $p \neq P_b$, giving $\ge Nb/d$ by Proposition~\ref{prop:away-vertex}. This suffices whenever $d \le (n + 1/n)b$.

  Assume therefore that $d > (n + 1/n)b$. Then $k = n$ and $b/n < e \le b - 1$. By Lemma~\ref{lem:k-equals-n}(i), $r \le s$ and $b \ge 3$.
  \begin{itemize}[leftmargin=1.6em]
    \item If $e = b - 1$, then $e \ge 2$. If some $u_{i_0} = 1$, then all other $u_i$ equal $b$, giving $r = n - 1 \ge 2 > 0 = s$, contradicting $r \le s$. Hence all $u_i \ge 2$ and any two sum to at least $b + 1$, giving $a_0 a_1 \ge 2(b - 1)$. By Corollary~\ref{cor:a0a1},
    \[
      \delta(X; H) \ge \frac{2N(b - 1)}{(n+1)b - 1} > \frac{2(b - 1)}{b} \ge \frac{4}{3} \ge \frac{N}{n} > \frac{N}{n + 1/n}.
    \]
    \item If $1 \le e \le b - 2$, Lemma~\ref{lem:k-equals-n}(ii) gives $a_0 a_1 \ge \min(e^2, ne)$. Whenever $a_0 a_1 \ge ne$, $e > b/n$ yields $\delta(X; H) \ge \frac{Nne}{nb + e} > \frac{N}{n + 1/n}$. Otherwise $s \ge 1$, $e < n$, and $a_0 a_1 = e^2$. If $s \ge 2$, Lemma~\ref{lem:k-equals-n}(iv) already gives $a_0 a_1 > b + e/n > (nb + e)/(n + 1/n)$ (as $e = 1$ is excluded by Lemma~\ref{lem:k-equals-n}(iii)).

    Finally, suppose $s = 1$ (so $r \le 1$). Then~\eqref{eq:s-r-budget} gives $(b - e) + (n - 1 - r) \le b - 1$, hence $e \ge n - r \ge n - 1$. Combined with $e < n$, this forces $e = n - 1$, $r = 1$, and equality in~\eqref{eq:s-r-budget}, so all $n - 2$ remaining $u_l$ equal $b - 1$. Thus the weights are $\bigl(n-1, n-1, (b-1)^{n-2}, b, b\bigr)$ and $d = nb + n - 1$. If $b \le (n-1)^2 - 1$, then $nb + n - 1 \le n(n-1)^2 - 1 < (n-1)^2(n + 1/n)$, so Corollary~\ref{cor:a0a1} gives $\delta(X; H) > \frac{N}{n + 1/n}$. If $b \ge (n-1)^2$:
    \begin{itemize}[leftmargin=1.4em]
      \item when $n = 3$, $2 = e > b/3$ gives $b \in \{4, 5\}$; weights $(2, 2, 3, 4, 4)$ fail ambient well-formedness ($\gcd(2, 2, 4, 4) = 2$), while $(2, 2, 4, 5, 5)$ with $d = 17$ contains $\PP(2, 2, 4) \subset X_{17} \cap \Sing\PP$, violating well-formedness;
      \item when $n \ge 4$, $b - 1 \ge n(n - 2) > 2n - 1$, whereas $d \equiv 2n - 1$, $d - (n - 1) \equiv n$, and $d - b \equiv 2n - 2 \pmod{b - 1}$ all lie strictly in $(0, b - 1)$; hence $F$ and all its partials vanish at the coordinate point $P_{b-1}$, contradicting quasi-smoothness.
    \end{itemize}
  \end{itemize}
\end{enumerate}

\medskip
\noindent\emph{Part 2: $n = 2$.}
If $b = 1$, or $b \mid d$ with $d \le 2b$, Propositions~\ref{prop:vertex} and~\ref{prop:away-vertex} give $\delta(X; H) \ge 3/2$. If $b > 1$ and $d = 3b$, then $a_0 + a_1 + a_2 = 2b + 1$ with $a_0 \ge 2$. If $a_0 = 2$, then $(a_1, a_2) = (b - 1, b)$; when $b$ is even $\gcd(2, b, b) = 2$ violates ambient well-formedness, and when $b$ is odd $\gcd(2, b - 1) = 2 \nmid 3b$ gives $\PP(2, b - 1) \subset X_{3b} \cap \Sing\PP$, violating surface well-formedness. Thus $a_0 \ge 3$, which forces $b \ge 5$ (since $b = 4$ gives $(3, 3, 3, 4)$). As $a_0 + a_1 \ge b + 1$ and $3 \le a_0 \le a_1 \le b$, we get $a_0 a_1 \ge 3(b - 2)$ and $\delta(X; H) \ge \frac{3(b-2)}{b} \ge \frac{9}{5} > \frac{3}{2}$.

Suppose now $b > 1$ and $b \nmid d$, so $d = 2b + e$ ($1 \le e < b$) and $u_1 + u_2 = b + 1$ with $u_1 \le u_2$. By Proposition~\ref{prop:vertex}, $\delta_{P_b}(X; H) \ge 3/2$. If $u_1 = 1$, then $u_2 = b$, so $r = 1 \implies s \ge 1$ by Lemma~\ref{lem:k-equals-n}(i) $\implies e = 1$, giving $(1, 1, b, b)$ with $d = 2b + 1$, which violates surface well-formedness since $\gcd(b, b) = b \nmid d$. Hence $2 \le u_1 \le u_2 \le b - 1$ and $b \ge 3$. Suppose $2 a_0 a_1 < d = 2b + e$ (otherwise Corollary~\ref{cor:a0a1} gives $\delta(X; H) \ge 3/2$). By quasi-smoothness at $P_{u_2}$, $u_2$ must divide one of the four positive integers
\[
  d - 2u_2 = 2u_1 + e - 2, \quad d - e - 2u_2 = 2u_1 - 2, \quad d - u_1 - 2u_2 = u_1 + e - 2, \quad d - b - u_2 = u_1 + e - 1.
\]
\begin{itemize}[leftmargin=1.6em]
  \item \emph{Case $e = 1$.} The four integers are $2u_1 - 1, 2u_1 - 2, u_1 - 1, u_1$ (all in $(0, 2u_2)$). Clearly $u_2 \nmid (u_1 - 1)$; if $u_2 = u_1$ then $\gcd(u_1, u_2) = u_1 \nmid (4u_1 - 1)$, violating well-formedness; if $u_2 = 2u_1 - 2$ then $b = 3u_1 - 3$, $d = 6u_1 - 5$, so $u_1 = 2$ gives $(1, 2, 2, 3)_7$ ($\gcd(2, 2) \nmid 7$) and $u_1 \ge 3$ gives $\gcd(u_2, b) = u_1 - 1 \nmid d$, violating well-formedness. Thus $u_2 = 2u_1 - 1$, $b = 3u_1 - 2$, $d = 6u_1 - 3$. Quasi-smoothness at $P_{u_1}$ forces $u_1 \mid 1, 2, 3,$ or $4$, hence $u_1 \in \{2, 3, 4\}$. Here $u_1 = 2$ gives $(1, 2, 3, 4)_9$ ($\gcd(2, 4) \nmid 9$) and $u_1 = 4$ gives $(1, 4, 7, 10)_{21}$ ($\gcd(4, 10) \nmid 21$), leaving uniquely $(1, 3, 5, 7)$ with $d = 15$.
  \item \emph{Case $e = 2$.} Ambient well-formedness excludes three even weights, forcing $b, u_1, u_2$ all odd. If $u_1 = u_2 = (b+1)/2$, then $2 a_0 a_1 = 2b + 2 = d$, contradiction. If $u_1 < u_2$, the four integers $2u_1, 2u_1 - 2, u_1, u_1 + 1$ lie in $(0, 2u_2)$ and none is an odd multiple of $u_2$ (as $u_1 + 1$, $2u_1$, and $2u_1 - 2$ are even while $0 < u_1 < u_2$), contradiction.
  \item \emph{Case $e \ge 3$.} If $u_1 = 2$ ($u_2 = b - 1$), the four integers are $e + 2, 2, e, e + 1$: $b - 1 \mid 2$ contradicts $e \ge 3$; $e = b - 1$ gives $2 a_0 a_1 = 4(b-1) \ge 3b - 1 = d$ ($b \ge 4$); $e = b - 2$ gives $4(b-2) \ge 3b - 2$ for $b \ge 6$, while $b = 5$ gives $(2, 3, 4, 5)_{13}$ ($\gcd(2, 4) \nmid 13$); $e = b - 3$ gives $4(b-3) \ge 3b - 3$ for $b \ge 9$, while $b \in \{6, 7, 8\}$ give $(2, 3, 5, 6)_{15}$, $(2, 4, 6, 7)_{18}$, $(2, 5, 7, 8)_{21}$, all non-well-formed. Thus $u_1 \ge 3$ and $b \ge 5$. If $e > u_2$, then $2 a_0 a_1 = 2 u_1 u_2 \ge 6(b - 2) \ge 3b - 1 \ge d$, contradiction. Hence $3 \le e, u_1 \le u_2$ with $2 e u_1 < 2b + e = 2(u_1 + u_2 - 1) + e$, so
  \[
    u_2 > (e - 1) u_1 - \frac{e}{2} + 1.
  \]
  If $e \ge 4$, then $(e - 1)u_1 - \frac{e}{2} + 1 - (2u_1 + e - 2) = (e - 3)u_1 - \frac{3}{2}(e - 2) \ge \frac{3}{2}(e - 4) \ge 0$, so all four positive integers lie strictly in $(0, u_2)$, contradicting quasi-smoothness at $P_{u_2}$. If $e = 3$, then $u_2 \ge 2u_1$, so among $2u_1 + 1, 2u_1 - 2, u_1 + 1, u_1 + 2$ only $u_2 = 2u_1 + 1$ is possible ($b = 3u_1$, $d = 6u_1 + 3$). Then $u_1 = 3$ violates ambient well-formedness ($\gcd(3, 3, 9) = 3$) and $u_1 \ge 4$ violates surface well-formedness ($\gcd(u_1, 3u_1) = u_1 \nmid (6u_1 + 3)$).
\end{itemize}

It remains to verify $\delta(X_{15}; H) \ge 3/2$ for $X_{15} \subset \PP(1, 3, 5, 7)_{x, y_1, y_2, t}$. At $P_7$, Proposition~\ref{prop:vertex} gives $\delta_{P_7} \ge 3/2$ (attained on $x t^2 + y_1^5 + y_2^3 + x^{15} = 0$, where $A_X(\ord_E) = 8/7$ and $S_H(\ord_E) = 16/21$ by the calculation of Section~\ref{sec:thm-B}). At any point $p$ with $x(p) \neq 0$, Corollary~\ref{cor:a0a1} with $z_j = x$ gives $\delta_p \ge \frac{3 \cdot 3 \cdot 5}{15} = 3$. Finally, let $C := (x = 0) \subset X_{15}$, cut out in $\PP(3, 5, 7)$ by $G(y_1, y_2, t) = \alpha y_1^5 + \beta y_2^3 + \gamma y_1 y_2 t = 0$. Quasi-smoothness of $X_{15}$ at $P_3$ and $P_5$ forces $\alpha \neq 0$ and $\beta \neq 0$ (since $3 \nmid 14, 10, 8$ and $5 \nmid 14, 12, 8$). Direct inspection of the partials $(5\alpha y_1^4 + \gamma y_2 t,\, 3\beta y_2^2 + \gamma y_1 t,\, \gamma y_1 y_2)$ shows that $C$ is irreducible, reduced, and smooth at every point $p \in C \setminus \{P_7\}$ (and $X_{15}$ is smooth there since $p \notin \{P_3, P_5, P_7\}$). Because $H \cdot C = H^2 = 1/7$, on $C^\nu$ we have $\delta_p(C^\nu; H|_C) = 2 / (H \cdot C) = 14$, and Lemma~\ref{lem:cut}(i) yields $\delta_p(X_{15}; H) \ge \min\{3, \frac{3}{2} \cdot 14\} = 3$. Uniform K-stability follows from~\cite[Theorem~B]{BJ20}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:N-over-n}]
Part~(i) was already proved in Cases~(1)--(3) of Part~1 of the proof of Theorem~\ref{thm:main} (note that $b \mid d$ with $d = Nb$ gives $\delta \ge 4/3 \ge \frac{n+1}{n}$ for all $n \ge 3$, while $b \nmid d$ with $d < nb$ gives $Nb/d > N/n$).

For part~(ii), suppose $b > 1$, $b \nmid d$, and $d = nb + e$ ($1 \le e < b$). At $P_b$, Proposition~\ref{prop:vertex} gives $\delta_{P_b}(X; H) \ge N/n$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em]
  \item If $e = 1$, Lemma~\ref{lem:k-equals-n}(iii) shows that $z_0 = x$ is the unique unit-weight coordinate, $r = s = 0$, and $a_1 a_2 \ge n(b - 1) > d/n$. For every $p \in X$ with $x(p) \neq 0$, Corollary~\ref{cor:a0a1} with $z_j = x$ gives $\delta_p(X; H) \ge \frac{N a_1 a_2}{d} > \frac{N}{n}$.

  On $H_0 = (x = 0) \subset \PP(u_1, \dots, u_n, b)$, the singular locus of the affine cone of $H_0$ is disjoint from the ample hypersurface $\{\partial_x F|_{x=0} = 0\} \subset \PP(u_1, \dots, u_n, b)$ by quasi-smoothness of $X$. Hence the non-quasi-smooth locus of $H_0$ in $\PP(u_1, \dots, u_n, b)$ is finite (dimension at most~$0$). Since $\dim H_0 = n - 1 \ge 2$, $H_0$ is irreducible, reduced, and normal (by Serre's criterion $R_1 + S_2$), with $H_0 \sim H$. Let $p \in H_0 \setminus \{P_b\}$ be a quasi-smooth point of $H_0$. Then near $p$ the pair $(X, H_0)$ satisfies Lemma~\ref{lem:cut}(ii), and applying Corollary~\ref{cor:a0a1} to $H_0 \subset \PP(u_1, \dots, u_n, b)$ (of dimension $n - 1$ and degree $d = nb + 1$, where every weight is at least $n$ and the product of any two distinct weights is at least $n(b - 1)$) gives
  \[
    \delta_p\bigl(H_0, \Diff_{H_0}(0); H|_{H_0}\bigr) \ge \frac{n \cdot n(b - 1)}{nb + 1} > 1
  \]
  (as $n^2(b - 1) - (nb + 1) = n(n - 1)b - n^2 - 1 \ge n^3 - n^2 - n - 1 > 0$ for $n \ge 3$ and $b \ge n + 1$). Lemma~\ref{lem:cut}(ii) therefore gives $\delta_p(X; H) \ge \min\bigl\{n + 1,\, \frac{n+1}{n} \delta_p(H_0, \Diff_{H_0}(0); H|_{H_0})\bigr\} > \frac{n+1}{n}$.
  \item If $e \ge 2$, the case $e = b - 1$ already gives $\delta(X; H) > 4/3 \ge N/n$ globally (as shown in the proof of Theorem~\ref{thm:main}). For $2 \le e \le b - 2$, Lemma~\ref{lem:k-equals-n}(iv) gives $a_0 a_2 > d/n$ and $a_1 a_2 > d/n$. Hence for any $p \in X \setminus \{P_b\}$ with $z_0(p) \neq 0$, or $z_1(p) \neq 0$, or $\frac{\partial F}{\partial z_k}(p) \neq 0$ for some $k \ge 2$, Corollary~\ref{cor:a0a1} yields $\delta_p(X; H) \ge \frac{N a_0 a_2}{d} > \frac{N}{n}$. The remaining locus $\Sigma_{01} \subset \PP(a_2, \dots, a_{n+1})$ is disjoint from $\{\partial_{z_0} F = \partial_{z_1} F = 0\}$ by quasi-smoothness of $X$, hence has dimension at most~$1$. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Sharpness of the global bounds and the $\frac{n+1}{n}$ question]
\label{rem:sharpness-n}
For $n = 3$, the integral, well-formed, quasi-smooth threefold
\[
  X_{20} = \bigl(x t^3 + y_1^5 y_2 + y_1^3 t y_3 + y_2^4 + y_3^4 + x^{10} = 0\bigr) \subset \PP(2, 3, 5, 5, 6)_{x, y_1, y_2, y_3, t}
\]
satisfies $\frac{Nb}{d} = \frac{N a_0 a_1}{d} = \frac{6}{5} = \frac{n(n+1)}{n^2+1}$, showing that~\eqref{eq:thm-main} is exact for the global combination of Propositions~\ref{prop:away-vertex} and~\ref{prop:vertex} with the global form of Corollary~\ref{cor:a0a1} at $n = 3$. More generally, for every $n \ge 3$, the integral, well-formed, quasi-smooth family
\[
  X_{(n+1)^2} = \Bigl(x t^n + y_1^{n+1} y_2 + \sum_{i=2}^n y_i^{n+1} + x^{(n+1)^2} = 0\Bigr) \subset \PP\bigl(1,\, n,\, (n+1)^{n-1},\, n+2\bigr)
\]
has $\max\bigl(\frac{Nb}{d}, \frac{N a_0 a_1}{d}\bigr) = \frac{n+2}{n+1}$, exceeding $\frac{n(n+1)}{n^2+1}$ by only $\frac{2}{(n+1)(n^2+1)}$. Nevertheless, Theorem~\ref{thm:N-over-n} gives $\delta(X; -K_X) \ge \frac{n+1}{n}$ on both explicit equations above (since $H_0$ on $X_{(n+1)^2}$ is quasi-smooth away from $P_{n+2}$, and $\Sigma_{01} = \varnothing$ on $X_{20}$). It is natural to ask whether $\delta(X; -K_X) \ge \frac{n+1}{n}$ holds for \emph{every} integral, well-formed, quasi-smooth index-one weighted hypersurface in all dimensions $n \ge 3$.
\end{remark}

\section{The sharp family bound and scope}
\label{sec:thm-B}

\subsection{Proof of Theorem~\ref{thm:family}}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Set $b := N = n + 1 \ge 5$ and $d := 2b + 1 = 2n + 3$, so $k = 2$, $e = 1$, $a = 1/(2b+1)$, and $B = b + 1$. Note $a(kb + 1) = 1$. For every member of the family, Propositions~\ref{prop:away-vertex} and~\ref{prop:vertex} yield
\[
  \delta(X; -K_X) \ge \min\left\{\frac{Nb}{2b+1},\; \frac{N}{2 - 1/(2b+1)},\; \frac{N(b+1)}{2b+n}\right\} = \frac{N(b+1)}{2b+n} = \frac{(n+1)(n+2)}{3n+2}.
\]
Indeed, the second term exceeds the first since $(2b+1)^2 > b(4b+1)$, and comparing the first with the third after canceling $N$ gives $b(2b+n) - (2b+1)(b+1) = (n - 3)b - 1 > 0$ for $n \ge 4$.

Let $x_1, \dots, x_{n-1}$ have weight $1$ (note $n - 1 \ge 3$) and let $U, V, t$ have weights $2, 2, b$. Define
\begin{equation}
\label{eq:sharp-eq}
  F := x_1 t^2 + x_2 U^b + x_3 V^b + \sum_{i=1}^{n-1} x_i^{2b+1} = 0.
\end{equation}
In each decoupled pair $z^d + z T^h$ ($h \in \{2, b\}$), the partials vanish together only when $z = T = 0$, so the affine cone is smooth away from the origin. Any nontrivial factorization would yield a nonzero common zero (a singular point away from the vertex), so $X$ is integral. The ambient space is well-formed and its nontrivial stabilizer strata lie inside the coordinate plane $\{x_1 = \dots = x_{n-1} = 0\}$ of dimension $2$; since $n \ge 4$, $X$ is well-formed.

Take $x := x_1$ and $y := (x_2, \dots, x_{n-1}, U, V)$, writing $F = x t^2 + J(x, y)$ with $J(0, y) \neq 0$. Here $g = 1$, and for $v := \ord_E$ on the projection graph, Lemma~\ref{lem:discrepancies} gives $A_X(v) = (b+1)/b$. At $s = 0$ we have $x = -s^2 J(0, y) + O(s^3)$. In degree $m$, take the basis of monomials $x^j t^r y^\alpha$ not divisible by $x t^2$ (division comparing the $t$-exponent first). By~\eqref{eq:discrep-and-vX},
\[
  b\, v_X(x^j t^r y^\alpha) = m + b(2j - r) = dj + u \cdot \alpha.
\]
This basis is adapted to $v$: when $j = 0$, $2j - r = -r \le 0$ determines $r$; when $j > 0$, $r \in \{0, 1\}$ and $(j, r) \mapsto 2j - r$ is a bijection onto $\ZZ_{\ge 1}$. For each fixed $(j, r)$, the leading $s$-coefficients $(-J(0, y))^j y^\alpha$ are linearly independent, so no cancellation at the same level can increase the order.

Recording the degree by $T$ and $b v_X$ by $q$, the basis has generating function
\[
  \Phi(T, q) = \frac{1 - T^d q^d}{(1 - T q^d)(1 - T^b) \prod_{i=1}^n (1 - T^{u_i} q^{u_i})}.
\]
At $q = 1$, the leading term of $(q \partial_q \Phi)/\Phi$ at $T = 1$ is $(d + n - 1)/(1 - T)$ (with $d$ from $x$, $1$ from each $y_i$, and $-1$ from the relation), while $\Phi(T, 1)$ has a pole of order $n + 1 \ge 5$ at $T = 1$. At any root of unity $\zeta \neq 1$, at most three nonunit weights $(2, 2, b)$ contribute (and $1 - T^d$ cancels in $(q \partial_q \Phi)|_{q=1}$), so $\zeta$ has pole order at most $3 < n + 1$ in $\Phi(T, 1)$ and at most $4 < n + 2$ in $(q \partial_q \Phi)|_{q=1}$, leaving the leading asymptotics unaffected. Comparing factorial ratios yields
\[
  S_H(v) = \frac{d + n - 1}{Nb} = \frac{2b + n}{Nb}, \qquad
  \frac{A_X(v)}{S_H(v)} = \frac{N(b+1)}{2b+n} = \frac{(n+1)(n+2)}{3n+2},
\]
proving~\eqref{eq:thm-family}.
\end{proof}

\begin{remark}[Comparison with one nonunit weight]
\label{rem:one-nonunit}
Taking $k = 2$, $e = 1$, and $u_i = 1$ in Set-up~\ref{setup:vertex} gives $n = b + 1 \ge 3$ and $X_{2b+1} \subset \PP(1^{n+1}, b)$. The second endpoint in~\eqref{eq:vertex-bound} is $n(n+1)/(2b + n)$ and is smaller than the first. For quasi-smooth $F = x t^2 + J(x, y)$ with $J(0, y) \neq 0$, the same calculation with all $u_i = 1$ gives the reverse inequality along $v = \ord_E$, recovering the generalized Eckardt case of~\cite[Corollary~7.12]{CFST26}. Theorem~\ref{thm:family} adds two weights equal to $2$, and its lower bound holds for arbitrary middle term $t G_1$.
\end{remark}

\subsection{A nonterminal threefold and the scope of the method}

\begin{example}
\label{ex:threefold-41}
In $\PP(2, 3, 7, 13, 17)_{x, y, z, u, t}$, consider
\[
  X_{41} \colon \quad x^{19} y + y^8 t + t^2 z + z^4 u + u^3 x = 0.
\]
The weights are pairwise coprime, none divides $41 = \sum a_i - 1$, and each term has weight $41$. At any critical point, a zero coordinate forces all preceding coordinates in the cycle to vanish; if all are nonzero, multiplying each gradient equation by its own variable and taking the product yields the contradiction $19 \cdot 8 \cdot 2 \cdot 4 \cdot 3 = (-1)^5$. Thus $X_{41}$ is integral, well-formed, and quasi-smooth. At the origin of $z = 1$, eliminating $u$ gives the quotient singularity $\frac{1}{7}(2, 3, 3) \cong \frac{1}{7}(3, 1, 1)$ (taking the fifth power of the generator). The weighted blow-up of weights $(3, 1, 1)$ has log discrepancy $5$ upstairs and ramification index $7$, giving log discrepancy $5/7 < 1$ downstairs; hence $X_{41}$ is nonterminal.

Here $n = 3$, $N = 4$, $b = 17$, $d = 41$, $k = 2$, $e = 7$, $a = 7/41$, and $B = 18$. The two endpoints of Proposition~\ref{prop:vertex} are $164/75$ and $2952/1313$, both exceeding $Nb/d = 68/41$ from Proposition~\ref{prop:away-vertex}. Hence every integral, well-formed, quasi-smooth member $X_{41} \subset \PP(2, 3, 7, 13, 17)$ satisfies $\delta(X; -K_X) \ge 68/41$.
\end{example}

\begin{remark}[Scope]
\label{rem:scope}
Theorem~1.1 of~\cite{ST24} requires some nonunit weight to divide $d$; both Theorem~\ref{thm:family} and Example~\ref{ex:threefold-41} fall outside that hypothesis. Our proof of Theorem~\ref{thm:main} relies on the index-one identity~\eqref{eq:B-identity}, especially to ensure $k \le n$ in Proposition~\ref{prop:vertex}, and gives no assertion for arbitrary positive index or higher-codimension complete intersections. Sharpness in Theorem~\ref{thm:family} concerns that family alone, and for $n \ge 3$ we make no optimality claim for the dimension bound~\eqref{eq:thm-main}.
\end{remark}

\bibliographystyle{amsalpha}
\bibliography{refs}

@article{AZ22,
  author  = {Abban, H. and Zhuang, Z.},
  title   = {{$K$}-stability of {F}ano varieties via admissible flags},
  journal = {Forum Math. Pi},
  volume  = {10},
  year    = {2022},
  pages   = {Paper No. e15, 43 pp.}
}

@article{BJ20,
  author  = {Blum, H. and Jonsson, M.},
  title   = {Thresholds, valuations, and {$K$}-stability},
  journal = {Adv. Math.},
  volume  = {365},
  year    = {2020},
  pages   = {Paper No. 107062, 57 pp.}
}

@misc{CFST26,
  author = {Campo, L. and Fujita, K. and Sano, T. and Tasin, L.},
  title  = {{$K$}-stability of {F}ano weighted hypersurfaces via plt flags and convex geometry},
  year   = {2026},
  note   = {arXiv:2601.02974v1}
}

@misc{CO24,
  author = {Campo, L. and Okada, T.},
  title  = {{$K$}-stability of {F}ano threefold hypersurfaces of index $1$},
  year   = {2024},
  note   = {arXiv:2409.09492v3}
}

@article{CPS21,
  author  = {Cheltsov, I. and Park, J. and Shramov, C.},
  title   = {Delta invariants of singular del {P}ezzo surfaces},
  journal = {J. Geom. Anal.},
  volume  = {31},
  number  = {3},
  year    = {2021},
  pages   = {2354--2382}
}

@misc{JKW26,
  author = {Jeong, D. and Kim, I.-K. and Won, J.},
  title  = {Numerical classification and {$K$}-stability of weighted del {P}ezzo surfaces},
  year   = {2026},
  note   = {arXiv:2612.16086v1}
}

@article{Kaw07,
  author  = {Kawakita, M.},
  title   = {Inversion of adjunction on log canonicity},
  journal = {Invent. Math.},
  volume  = {167},
  number  = {1},
  year    = {2007},
  pages   = {129--133}
}

@book{KM98,
  author    = {Koll{\'a}r, J. and Mori, S.},
  title     = {Birational geometry of algebraic varieties},
  series    = {Cambridge Tracts in Mathematics},
  volume    = {134},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {1998}
}

@article{LM09,
  author  = {Lazarsfeld, R. and Musta{\c{t}}{\u{a}}, M.},
  title   = {Convex bodies associated to linear series},
  journal = {Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4)},
  volume  = {42},
  number  = {5},
  year    = {2009},
  pages   = {783--835}
}

@article{PS22,
  author  = {Poonen, B. and Slavov, K.},
  title   = {The exceptional locus in the {B}ertini irreducibility theorem for a morphism},
  journal = {Int. Math. Res. Not. IMRN},
  number  = {6},
  year    = {2022},
  pages   = {4503--4513}
}

@misc{ST24,
  author = {Sano, T. and Tasin, L.},
  title  = {Delta invariants of weighted hypersurfaces},
  year   = {2024},
  note   = {arXiv:2408.03057v3}
}

\end{document}